\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb,booktabs}
\usepackage[margin=1.13in,headheight=15pt,headsep=20pt]{geometry}
\usepackage[hidelinks,pdfusetitle]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\DeclareMathOperator{\Ent}{Ent}
\newcommand{\E}{\mathbb E}

\newcommand{\one}{\mathbf 1}
\newcommand{\tree}{\mathbb T_d}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\title[Pressure on locally tree-like bipartite graphs]{A sharp lower bound for spin models on locally tree-like regular bipartite graphs}
\author{Jack Koch}
\date{December 29, 2026}

\begin{document}
\begin{abstract}
For a fixed positive finite interaction on a $d$-regular bipartite graph,
we give a sharp lower bound for the limiting pressure as the graphs
converge locally to the regular tree. The bound per edge is the logarithm
of the $L^{d/(d-1)}\to L^d$ operator norm. It holds for every such
sequence, with equality along some simple sequences. In particular, a
fixed strictly positive mean-one interaction on a finite alphabet cannot have an exponentially small
homomorphism density on nearly Ramanujan cubic bipartite graphs.
We prove the bound by evolving trial measures on two graph sequences
in parallel. A sparsity argument on the comparison sequence isolates
the relevant tree Gibbs law, even when other Gibbs laws exist. An appendix treats bounded varying
interactions with a uniform positive floor and, under an additional
sparsity hypothesis, hard constraints.
\end{abstract}
\maketitle

\section{The pressure bound}
The first moment of a partition function on random regular bipartite
graphs leads to a simple candidate for its exponential rate. Does that
rate give a lower bound on a \emph{prescribed} graph sequence?
We prove that it does for fixed strictly positive interactions whenever
the graphs converge locally to the regular tree. Neither expansion of
the prescribed graphs nor uniqueness of the Gibbs measure on the tree
is required.

Fix an integer $d\ge3$ and put $b=d-1$, $p=d/(d-1)$. Give two finite
alphabets full-support probability laws $\pi_L,\pi_R$. A nonnegative
matrix $A$ with these row and column alphabets acts by integration
against the column law. Its adjoint uses the row law. Write
\begin{equation}\label{eq:norm}
 s(A)=\|A\|_{L^p(\pi_R)\to L^d(\pi_L)}
 =\max_{\substack{f,h\ge0\\\|f\|_p=\|h\|_p=1}}
       \sum_{i,j}\pi_L(i)\pi_R(j)A(i,j)f(i)h(j).
\end{equation}
The equality follows from positivity and duality. For a finite bipartite
graph $G$ with specified parts $L,R$, give the vertices independent
letters from the laws on their sides. Define
\[
 t(G,A)=\E\!\!\prod_{uv\in E(G),\,u\in L} A(X_u,X_v).
\]
Each edge is taken once, with multiplicities. Labels may coincide.
Call a sequence \emph{locally tree-like} if, for every fixed radius,
the fraction of vertices whose ball is not a tree tends to zero.
Two parallel edges form a cycle of length two.

\begin{theorem}\label{thm:pressure}
Let $A$ be strictly positive and fixed. On any locally tree-like
sequence of finite $d$-regular bipartite graphs of orders tending to
infinity,
\begin{equation}\label{eq:pressure}
 \liminf_{n\to\infty}|E(G_n)|^{-1}\log t(G_n,A)\ \ge\ \log s(A).
\end{equation}
For each such model there is a locally tree-like sequence of simple
$d$-regular bipartite graphs on which the limit equals $\log s(A)$.
\end{theorem}

\begin{corollary}\label{cor:seed}
The answer to MathSeeds MS000047 \cite{seed} is negative. Suppose $A$
is a fixed strictly positive symmetric matrix on one finite alphabet
with a common probability law and mean one. If $G_n$ are connected
simple cubic bipartite graphs of growing order with all adjacency
eigenvalues other than $\pm3$ bounded in absolute value by
$2\sqrt2+o(1)$, then for every $c>0$,
\[
                 t(G_n,A)>\exp(-c|V(G_n)|)
                 \quad\text{for all sufficiently large }n.
\]
\end{corollary}

\begin{proof}
Discarding both trivial eigenvalues $1$ and $-1$, the spectral
radius of the normalized adjacency operator is
at most $2\sqrt2/3+o(1)$. The fixed-length estimate of
Ab\'ert, Glasner and Vir\'ag \cite[Theorem~1]{agv} bounds the density
of nontrivial closed walks of any fixed length by a constant times the
excess of this radius over the tree value plus an error tending to
zero. In particular there are $o(|V(G_n)|)$ simple cycles of each fixed
length. The center of each nontree ball lies within its radius of
a cycle of bounded length. Bounded degree now gives local convergence.
Use $f=h=1$ in \eqref{eq:norm} and $|E|=3|V|/2$.
\end{proof}

The scale matters. A cubic counterexample at girth six is known
\cite{cubic}. When $s(A)=1$, \eqref{eq:pressure} still permits a
negative logarithm of order $o(|V|)$. It also leaves open the
possibility of violations at arbitrarily large girth with a varying
interaction. Appendix~\ref{hard-sec:appendix} gives a uniform
extension to varying kernels on simple graphs. When zeros are
allowed it uses an extra hypothesis on small vertex sets of the input.
Neither the appendix nor that hypothesis is used for
Corollary~\ref{cor:seed}.

\subsection{Relation to earlier work}
The induced norm in \eqref{eq:norm} is familiar from the first moment
of random bipartite spin models. Galanis, \v{S}tefankovi\v{c} and
Vigoda \cite[\S3]{gsv} use matrix norms to analyze both the first and
second moments for random unions of perfect matchings. The point of
Theorem~\ref{thm:pressure} is the lower bound for \emph{every} prescribed
locally tree-like sequence, including atypical ones. Graph covers and
the Bethe entropy are related in \cite{vontobel}. In special classes
one can prove finite Bethe lower bounds, for example for log-supermodular
models \cite{ruozzi}. Csikv\'ari \cite[Theorem~1.16]{csik} obtains
tree-extremal comparisons under monotonicity on $2$-lifts. Csikv\'ari also asks whether the exponential rate converges along
every sequence of regular bipartite graphs of girth tending to infinity
\cite[Problem~9.2]{csik}. For a symmetric interaction on a common
alphabet the vertex weights in our formulation can be absorbed into
the entries by replacing $A(i,j)$ with
$\pi(i)^{1/d}A(i,j)\pi(j)^{1/d}$. Our result gives a sharp lower
bound in this setting. We leave the upper bound and the convergence
question open. Results on limiting free energies include weak interactions \cite{bckl},
factor models under tree hypotheses \cite{dms}, two-spin systems \cite{ss} and the random cluster
model \cite{bbc}. Our starting data are an arbitrary positive finite
matrix and a prescribed bipartite sequence. We seek a lower bound
sharp over sequences, without assuming convergence of the pressure
on each sequence.

The proof uses an entropy criterion for local laws on random regular
graphs, in the spirit of \cite{bs,bbs}, and the relation between
Glauber dynamics and Gibbs limits \cite{shriver}. In particular, the
fact that a random graph typically realizes a process must be
distinguished from the existence of many models on each prescribed
sequence. The latter conclusion will follow from tracking a
finite-volume entropy throughout the construction.

\subsection{Proof strategy}
After a change of measure we interpolate from independent spins to a
Markov interaction $P$ of norm one. The associated broadcast process
on the tree is denoted by $\nu_t$. Our induction transports this law
over a fine mesh of parameters. At a mesh step of length $h$, changing
the interaction costs $O(h^2)$ in pressure because the starting edge
marginal is exact in the limit. Local heat-bath steps then increase
pressure and give a Gibbs law at the new parameter.

The identification of this Gibbs law is the issue. The same finite
number of local updates has the same local limit on a second sequence,
chosen from independent perfect matchings. The first moment on that
sequence keeps the new law near the desired broadcast law. A geometric
argument using the sparsity of small sets on the second sequence
turns this proximity into equality. This permits the next step to
start with the exact limiting edge marginal again.

\section{The norm and the tree process}\label{sec:2}
All logarithms are natural. We write $H$ for Shannon entropy,
$D(\alpha\|\gamma)$ for relative entropy, and $\Ent(u)=\int u\log u$
for the relative entropy of a probability density with respect to its
base law. Terms of the form $0\log0$ vanish.

\subsection{The variational value}
Here is the precise connection with the homogeneous Bethe value.
Throughout this subsection $A$ is strictly positive. For a probability table $R$ with marginals $\alpha,\gamma$, put
\[
 \mathcal B_A(R)=\int\log A\,dR-D(R\|\pi_L\otimes\pi_R)
 +\frac1p\big[D(\alpha\|\pi_L)+D(\gamma\|\pi_R)\big].
\]
Then $\max_R\mathcal B_A(R)=\log s(A)$. Indeed, insert
$f=(\alpha/\pi_L)^{1/p}$ and $h=(\gamma/\pi_R)^{1/p}$ in
\eqref{eq:norm}. Jensen's inequality under $R$ applied to the ratio
$A(i,j)f(i)h(j)\pi_L(i)\pi_R(j)/R(i,j)$ gives the upper bound.
For equality, choose a maximizing pair $f,h$ in \eqref{eq:norm}.
Equality in H\"older with each function fixed separately gives
\[
 Ah=s(A) f^{p-1},\qquad A^*f=s(A)h^{p-1}.
\]
Both functions are strictly positive. The table proportional to
$A(i,j)f(i)h(j)\pi_L(i)\pi_R(j)$ has marginals
$\pi_L f^p,\pi_R h^p$, and gives equality in Jensen.

Use these new marginals as the base laws and put
\[
 P(i,j)=\frac{A(i,j)}
             {s(A) f(i)^{p-1}h(j)^{p-1}} .
\]
The two marginal integrals of $P$ equal one, and $s(P)=1$ by inserting
$fu,hv$ in the original norm bound. Since $d(p-1)=p$, the new partition
function on a $d$-regular graph equals $t(G,A)/s(A)^{|E(G)|}$.
Compare \cite[\S3]{gsv} and \cite{pw} for related reductions.
Henceforth in the proof $\pi_L,\pi_R$ denote the new laws. We call a kernel
with both marginal integrals one a Markov kernel.

\subsection{Contractions}
Set $P_t=1+t(P-1)$ for $0\le t\le1$, with $1$ denoting the constant
kernel. Both $P_t$ and its adjoint are contractions from $L^p$ to
$L^d$. Fix $0<T<1$. The estimates below are uniform for $0\le t\le T$
and valid in both directions. For these estimates $P$ itself may even
have zeros.

\begin{lemma}\label{lem:contract}
For centered $v$ and every probability density $u$,
\begin{equation}\label{eq:con}
 \|P_tv\|_2\le (T/b)\|v\|_2,\qquad
 \Ent(P_tu)\le(T/b)\Ent(u).
\end{equation}
\end{lemma}
\begin{proof}
Expanding $\|P(1+\epsilon v)\|_d\le\|1+\epsilon v\|_p$ to second
order gives $(d-1)\|Pv\|_2^2\le(p-1)\|v\|_2^2$. The constant kernel
kills $v$. For real $g$, Jensen's inequality and the adjoint norm
bound give
\[
 \int e^{(d/p)P^*g}\le \int(P^* e^{g/p})^d
              \le\left(\int e^g\right)^{d/p}.
\]
Apply the entropy variational formula to $u$ with test function
$(d/p)P^*g$. The result is
$\int (Pu)g-\log\int e^g\le(p/d)\Ent(u)$.
Taking the supremum over $g$ and using convexity when mixing with the
constant kernel gives the second inequality. For background on links
between hypercontractivity and data processing see \cite{agkn}.
\end{proof}

\subsection{Broadcast and messages}
Color the edges of each graph properly with $d$ colors by successively
removing perfect matchings, which exist by Hall's theorem. The same
description applies on the bipartite $d$-regular tree $\tree$ with
one edge of each color at each vertex. For the broadcast law $\nu_t$
start with a root spin of law $\pi$ on its side. Sample neighbors away
from the root independently conditional on the parent, with transition
density $P_t$ against the law on the new side. The joint edge law is
\[
                   \eta_t(i,j)=\pi_L(i)\pi_R(j)P_t(i,j).
\]
It has the specified marginals, so these prescriptions are consistent
under rerooting. When the starting side is unspecified, mix the two
sides with equal probabilities.

A message $m_{u\to v}$ is a density on the spin space at $v$.
Given a configuration, initialize $m^0_{u\to v}=P_t(X_u,\cdot)$,
transposing as necessary. Update using the incoming messages to $u$
excluding the reverse of the edge in question. Thus
\begin{equation}\label{eq:msg}
  m_{u\to v}^{j+1}
  =P_t\left(\frac{\prod_{i=1}^b m_i^j}{\int\prod_{i=1}^b m_i^j}\right).
\end{equation}
The operator here integrates on the side of $u$. We distinguish
parallel edge incidences. Every message lies between the minimum
and maximum of the kernel entries, uniformly bounded away from zero
and infinity on $[0,T]$.

On a tree, $m^j_{u\to v}$ is the posterior density at $v$ under the
broadcast law on observing the shell at distance $j$ from $u$ in
the branch cut off by $uv$ on the $u$ side. This follows by summing
over $X_u$ in the product of the likelihoods from the child branches.
In particular, it is a function of that shell alone.

The mutual information between the spin at the root of a $b$-ary
branch and the spins at depth $j$ is at most $T^j$ times the larger
of the two single-vertex entropies. Indeed the child observations are
conditionally independent given the root. Entropy subadditivity
bounds the information from their union by the sum of the individual
informations. Passing each child posterior to the parent multiplies
its expected relative entropy by at most $T/b$ by \eqref{eq:con}. Induction starts at depth zero.
Passing across one further edge shows that $\E_{\nu_t}\Ent(m^j)$ tends
to zero uniformly in $t$. Consequently, for every $\epsilon>0$,
\begin{equation}\label{eq:small}
 \sup_{0\le t\le T}\nu_t\{\|m^j-1\|_2>\epsilon\}\longrightarrow0.
\end{equation}
Indeed entropy has a positive minimum away from the constant density
on each finite probability simplex.

\section{A local isolation lemma}\label{sec:3}

We specify the approximation requirement. In a finite colored graph with a spin configuration, sample a uniform vertex of a specified side and read its rooted, edge-colored, spin-marked ball. Use both resulting empirical distributions. A sequence of random configurations \emph{realizes} a tree law if at every fixed radius both empirical distributions converge \emph{in probability} to those of the law. Realizability on a deterministic graph sequence permits a choice of such configuration laws. All laws under discussion are laws on the canonically edge-colored tree, with its vertices identified by reduced words in the colors starting at the root. Every limit is consistent under moving the root along a fixed color, since each color is a bijection between the two sides. The root convention below takes a fair mixture of the sides. In particular moving it by a fixed color word preserves the averaged law.

Call a graph $(\delta,\kappa)$-sparse on small sets if all sets $S$ of size at most $\delta |V|$ span at most $(1+\kappa)|S|$ edges. We will require this only of a separate comparison sequence.

The order of the constants will matter. First fix $P,T$, then choose
a contraction threshold, a trace length and $\kappa$. Only after
the comparison graphs have supplied $\delta$ do we choose a
radius and tolerance. None of these choices involves the mesh used
later.

\begin{lemma}[Local isolation]\label{lem:iso}
There is a $\kappa>0$ depending on the model and $T$ with the following property. For each $\delta>0$ there are a radius $r$ and a tolerance $\xi>0$ uniform in $0\le t\le T$. On a locally tree-like comparison sequence eventually sparse on small sets with these constants, any realizable Gibbs law for $P_t$ whose two radius-$r$ distributions are within total variation $\xi$ of those of $\nu_t$ is $\nu_t$.

\end{lemma}

Here Gibbs means that, given the outside, any finite set has the distribution with product base probabilities multiplied by all incident edge factors $P_t$ and normalized, including boundary edges.

\begin{proof}
\emph{Local contraction.}

For each message write $h=m-1$. Choose $\lambda'$ strictly between $T/b$ and $1/b$. For sufficiently small $\epsilon>0$, if at most one of the input deviations in \eqref{eq:msg} has $L^2$ norm greater than $\epsilon$, the output satisfies
\begin{equation}\label{eq:4}
\|h_{\rm out}\|_2\le\lambda'\sum_i\|h_i\|_2 .
\end{equation}
In fact the product is $1+\sum_i h_i+E$, with $\|E\|_2\le C\epsilon\sum_i\|h_i\|_2$. Each term of order at least two contains a small factor, all norms on the finite spaces are equivalent, and the messages are bounded. Its mean is $1+O(\epsilon)$. Centering the product projects away constants, and the first estimate of Section~\ref{sec:2} proves \eqref{eq:4}.

Call a directed message large when $\|h\|_2>\epsilon$. A large output has at least one large predecessor. With exactly one, its norm is at most $b\lambda'$ times the norm of that predecessor. Put $a=b\lambda'<1$ and take $\ell\ge2$ so large that $a^{\ell-1}$ times the uniform bound on the norm is below $\epsilon$. Following a large edge backwards along unique large predecessors must reach either the start time or a sender with at least two large inputs excluding the next vertex, after at most $\ell$ edges counting the initial edge. The traced path never immediately reverses.

\medskip\noindent\emph{Confinement on finite graphs.}

Let $D_{\ell}=1+d\sum_{j=0}^{\ell-1} b^j$ bound the size of a radius-$\ell$ ball. Choose
\[
           0<\kappa<\min\{1/(4\ell),1/(2D_{\ell})\}.
\]
Fix an initial time $r_0$ for this argument. Seed the vertices with some large outgoing message at time $r_0$, together with all vertices whose radius-$2\ell$ ball is not a tree. Close this set by repeatedly filling the interiors of simple paths of length at most $2\ell$ with endpoints already included. It suffices to use paths whose internal vertices are all new, as a path can be split at its already included vertices.

If there are $s_0$ seeds and the current size is $s$, the set spans at least $(1+1/(2\ell))(s-s_0)$ edges. Each step adding $k$ vertices adds $k+1$ edges with $1\le k<2\ell$. While $s\le\delta |V|$, sparsity therefore gives $s\le C_{\ell} s_0$, for example $C_{\ell}=8\ell$. For sufficiently small initial density this holds throughout. Indeed, a first crossing of $\delta |V|/2$ would still be within the sparse range for large graphs and violate that bound.

Every vertex receiving two large incoming messages simultaneously at or after $r_0$ lies in the closure. Induct on time, tracing both inputs backwards to seeds or to earlier vertices with two large inputs. If the starting vertex was not seeded by a cycle, the two paths form a simple path through it between vertices already in the closure. More explicitly, for an incoming message at time $j>r_0$ the
backward step along its last edge either finds a sender with two
large inputs at time $j-1$, or continues along a large input at
time $j-1$. At $r_0$ the sender is a seed, which gives the base case.
Both endpoints of the resulting path are therefore in the closure.
The starting receiver lies on its interior, and so is in the closure. Every sender of a large message at any subsequent time is within distance $\ell$ of the closure by the single backwards trace. The fraction of senders ever large from time $r_0$ onwards is thus at most $D_{\ell} C_{\ell} s_0/|V|$.

Take $r_0$ so large that under $\nu_t$ the probability that the root sends any large message at time $r_0$ is less than $\delta/(16D_{\ell} C_{\ell})$ by \eqref{eq:small} and a union bound over colors. This event uses radius at most $r_0+1$. Choose $r=r_0+1$ and $\xi$ so that even laws within this tolerance have probability less than $\delta/(8D_{\ell} C_{\ell})$. The choices are uniform because Section~\ref{sec:2} is uniform, even though the event uses $t$. On the realizing graphs the initial seed fraction is then below $\delta/(4D_{\ell} C_{\ell})$ with probability tending to one. For each fixed later time horizon, the event of ever sending a large message by then is local. Pass to the tree limit and then increase the horizon. In the tree law, the set of vertices ever sending a large message from time $r_0$ onward has root probability at most $\delta/4$.

\medskip\noindent\emph{Excluding recurrence.}

In the limiting tree, mark a directed edge if its message is large infinitely often. Call a marked edge $u\to v$ a branch if $u$ has at least two marked incoming edges other than $v\to u$. Every marked incoming edge at a vertex can be traced back along marked edges to a branch within $\ell$ edges. Indeed apply the bounded trace at arbitrarily late times, then pass to a subsequence with the same finite path and the same two predecessor directions at the branching end. All these edges are then marked.

For every branch take every marked incoming edge at its sender except the edge from its target. For each such incoming edge take \emph{all} nonbacktracking paths
of marked directed edges of length at most $\ell$ starting with a
branch edge and ending with that incoming edge. At least one exists
by the preceding trace argument. Let $U$ be the vertices of their union. A path begins with the witnessing branch edge and ends at the sender of the branch being witnessed. This is a measurable rule that does not depend on the root. The union of path edges has minimum degree at least two. The induced graph on $U$ can only have larger degrees. An internal vertex has its two path neighbors, and any sender of a branch has two paths arriving along different edges. Each branch used as a witness has these two incoming paths \emph{and} its outgoing edge in the union, hence degree at least three there. Every vertex of $U$ is within distance $\ell$ of such a vertex. Also every vertex of $U$ sends a marked message, so $u=\Pr(o\in U)\le\delta/4$.

Write $D$ for the event that the root belongs to $U$ and has at least three neighbors in $U$. Since every vertex in $U$ is within distance $\ell$ of this event, rerooting along at most $D_{\ell}$ reduced color words gives $u\le D_{\ell}\Pr(D)$. Consequently
\begin{equation}\label{eq:5}
\mathbb E\big[\mathbf1_{\{o\in U\}}\deg_U(o)\big]
                          \ge(2+1/D_{\ell})u .
\end{equation}
On the other hand realizability gives an upper bound $2(1+\kappa)u$. To see this, approximate membership in $U$ in probability by a finite colored spin-ball event, possible by cylinder approximation. Apply this rule at every finite vertex with a tree ball of the required radius, and exclude all other vertices. If the approximation error is below $\delta/4$, the limiting density is at most $u+\delta/4\le\delta/2$. With probability tending to one the finite set is within the sparse range. Its density and twice its spanned-edge count divided by order converge in probability to the corresponding tree quantities. In symbols, for the cylinder approximation $U'$ and its finite
versions $U'_n$, convergence in probability gives
\[
 \E[\one_{\{o\in U'\}}\deg_{U'}(o)]
 =\lim_n \E\frac{2|E(U'_n)|}{|V(G_n)|}
 \le 2(1+\kappa)\Pr(o\in U').
\]
Here the exceptional event that the density exceeds $\delta$ has
vanishing probability and the normalized degree sum is at most $d$.
Now let the approximation error tend to zero. At the root and all its neighbors the total disagreement probability is at most $d+1$ times the root error by rerooting. This proves the upper bound. By the choice of $\kappa$, \eqref{eq:5} forces $u=0$.

Any marked edge would give a branch, and each branch has a sender in $U$. The tree is countable and every fixed vertex has the same averaged probability by a color word. Thus there are almost surely no marked edges. Every fixed message converges to one. For each fixed $k$, all messages in the preceding depth-$k$ cone are eventually small, so \eqref{eq:4} bounds the limit superior of its norm deviation by $a^k\epsilon$. Let $k$ tend to infinity. Finally condition the Gibbs law on the outside of successively larger balls about any fixed connected finite subtree. The conditional weights inside the subtree are the ordinary tree weights times the incoming shell messages, by \eqref{eq:msg}. They converge almost surely to the free weights. Bounded convergence identifies all finite marginals with those of $\nu_t$. \end{proof}

\section{A comparison sequence}\label{sec:4}

Fix $T<1$. Let $n$ denote the size of one side. A random comparison graph consists of $d$ independent uniform perfect matchings between two sets of size $n$, each matching having its own color. The following estimates concern this ensemble only.

\subsection{Local structure} The graph is locally tree-like in probability by exposing any fixed number of matching steps. The probability of a collision in a fixed-radius exploration is $O(1/n)$. Also for any fixed $\kappa>0$ there is a $\delta>0$ such that the graph is $(\delta,\kappa)$-sparse on small sets with probability tending to one. In fact for a prescribed set of size $s$, choose $l=\lceil(1+\kappa)s\rceil$ among at most $ds$ matching slots from its left side. The probability they all land inside is at most $(s/n)^l$ by sampling without replacement in each color. For $s\le 2\delta n<n$ the union bound over choices of sets and slots is at most
\[
              \binom{2n}{s}2^{ds}(s/n)^{(1+\kappa)s}
                 \le [2^{d+1}\mathrm e(s/n)^\kappa]^s .
\]
Choose $\delta$ so the bracket is at most $1/2$ and sum, using convergence to zero for each fixed $s$.

\subsection{Weighted counts} For a graph $G$ let $Z_t(G;B)$ be the sum over configurations in an event $B$ of the product base probabilities times all edge entries of $P_t$. Write $Z_t(G)$ for the total. We claim that for any fixed radius $r$ and tolerance $\zeta>0$, uniformly for $0\le t\le T$,
\begin{equation}\label{eq:6}
\mathbb E_G Z_t(G)\le\exp(o(n)),\qquad
 \mathbb E_G Z_t(G;\text{bad})\le\exp(-c n)
\end{equation}
for some $c>0$ and large $n$. Bad means that either side's empirical marked radius-$r$ law differs from $\nu_t$ by more than $\zeta$ in total variation.

Write $\alpha,\gamma$ for the empirical spin laws on the two sides and $R_j$ for the empirical ordered spin pair table on matching $j$, with those marginals. There are polynomially many profiles. The total expected weight of a profile, without the bad restriction, has logarithm divided by $n$ equal to
\begin{equation}\label{eq:7}
(d-1)\big[D(\alpha\|\pi_L)+D(\gamma\|\pi_R)\big]
                   -\sum_{j=1}^d D(R_j\|\eta_t)
                   +O(\log(n+1)/n).
\end{equation}
Indeed the base assignments contribute the two negative marginal divergences. Conditional on the assignment, the probability of a matching table $R$ is
\[
 \frac{\prod_i(n\alpha_i)!\prod_l(n\gamma_l)!}
      {n!\prod_{i,l}(nR_{il})!},
\]
giving $-D(R\|\alpha\otimes\gamma)$ in the exponent. Add $\int\log P_t\,dR$ and use the marginal identities. All error terms are uniform by fixed alphabet size.

Test $D(R\|\eta_t)$ with $\log(f(i)h(j))$ for
\[
        f=(\alpha/\pi_L)^{1/p},\qquad h=(\gamma/\pi_R)^{1/p}.
\]
Approximate any zero entries by positive ones in the test. The result is at least $(D(\alpha\|\pi_L)+D(\gamma\|\pi_R))/p$, since $\int fh\,d\eta_t\le1$. The inequality is strict unless both marginals are the prescribed ones. In fact the constant component of $P_t$ has weight at least $1-T$ and contributes the product of the two $L^1$ norms, strictly below one unless both functions are constant. At the prescribed marginals the exponent in \eqref{eq:7} can vanish only at $R_j=\eta_t$ in every color. This proves the first estimate and gives a uniform negative gap outside any fixed neighborhood of these profiles, by compactness.

For profiles sufficiently close to the maximizing ones, all marginal and pair masses are bounded below uniformly. Given an assignment and its tables, a matching can be generated by making $nR_{il}$ slots of type $(i,l)$ and assigning the vertices of each spin uniformly to the corresponding slots independently on each side. Join matched slots. This gives the uniform conditional distribution since every consistent matching has the same number of representations. The weight is constant for a given profile. In a bounded exploration without collisions the next letter is sampled from the appropriate row or column of the matching table divided by the current marginal, with $O(1/n)$ error from the exposed slots. Indeed in each still unused part of a permutation the remaining order is uniform. Collision probabilities are $O(1/n)$ as well. The expected empirical ball laws tend uniformly to within $\zeta/2$ of the tree laws upon choosing the profile neighborhood sufficiently small and $n$ sufficiently large.

Transposing two entries of one assignment permutation changes at most two matching edges and affects $O_{r,d}(1)$ rooted balls. Expose the independent permutations one entry at a time. Different choices of the next entry can be coupled by one transposition, so each martingale increment for an empirical frequency is $O_{r,d}(1/n)$. There are $O_d(n)$ steps. Azuma's inequality and the finite number of ball types give conditional bad probability at most $\exp(-c' n)$ for large $n$. Combining with \eqref{eq:7} proves \eqref{eq:6}.

\subsection{Choosing the graphs} Use the $\kappa$ of Lemma~\ref{lem:iso} and the resulting $\delta$ here, and then take the corresponding $r,\xi$ of Lemma~\ref{lem:iso}. We may shrink $\delta$ to be in $(0,1)$. Use $\zeta=\xi/2$ in \eqref{eq:6}. For any fixed finite mesh of parameters in $[0,T]$, Markov's inequality and a union bound give a deterministic sequence $C_n$ of comparison graphs with the required sparsity, local convergence, and
\begin{equation}\label{eq:8}
\log Z_t(C_n)\le o(n),
          \qquad Z_t(C_n;\text{bad})\le \exp(-c n/2)
\end{equation}
at every mesh point. The rate $c$ and the local tolerance are fixed before choosing the mesh. More explicitly, take the upper bound $Z_t(C_n)\le e^{\sqrt n}$ times the polynomial first-moment bound from \eqref{eq:7}, and choose a growing sequence of local convergence radii by diagonalization. Multigraphs here are harmless since their exceptional neighborhoods have vanishing density.

\section{Free energy and local updates}\label{sec:5}

We normalize the pressure by the number of vertices throughout the proof.
For a law $\sigma$ on configurations of $G$ put
\[
 \Phi_t^G(\sigma)=\frac1{|V(G)|}
 \left(\sum_{uv\in E(G)}\mathbb E_\sigma\log P_t(X_u,X_v)
           -D(\sigma\|\pi^{V(G)})\right)
\]
with the appropriate product of side laws. The variational inequality $\Phi_t^G\le\log Z_t(G)/|V(G)|$ follows by subtracting the relative entropy to normalized Gibbs weights. If $\sigma$ is supported on $B$, the same inequality holds with $Z_t(G;B)$. Thus on $C_n$ any realizing laws with limit inferior pressure greater than $-c/4$ have limiting tree law within $\zeta$ at radius $r$. Otherwise the bad event has probability tending to one, by empirical convergence in probability. Split the variational bound over that event and its complement. The additional mixing entropy is at most $\log2$, and \eqref{eq:8} would give limit superior pressure at most $-c/4$.

Use independent uniform priorities at all vertices, refreshed every round. Simultaneously update the strict local minima by drawing at each such vertex $v$ from its single-site Gibbs conditional
\begin{equation}\label{eq:9}
\Gamma_{v,t}(x\mid X_{\partial v})\ \propto\
                       \pi_v(x)\prod_{u\sim v} P_t(x,X_u),
\end{equation}
with arguments ordered by side and incidences counted with multiplicity. Draw independently. This is a local rule on the tree and finite graphs. If configuration laws realize a tree law, after any fixed number of rounds they realize the law given by the same tree updates. Conditional expectations of empirical output frequencies are averages of bounded functions of a fixed larger input ball. Conditional variances tend to zero by independence of the fresh randomness on disjoint such balls. The limiting tree update does not require knowing any global features of the graph.

The pressure at fixed $t$ is nondecreasing under updates. Indeed, for a fixed update set $I$, which is independent of the spins and contains no adjacent vertices, multiplying the pressure gain by $|V(G)|$ gives exactly
\[
 \mathbb E_\sigma D\left(\sigma(X_I\mid X_{V\setminus I})\
              \middle\|\ \bigotimes_{v\in I}\Gamma_{v,t}\right).
\]
The entropy chain rule gives this identity. Randomizing $I$ only improves the averaged gain by concavity of pressure.

Here is a local consequence used to identify long-time limits. Denote by $B_a(v)$ a radius-$a$ ball with $a\ge1$. For each fixed $I$ bound this last divergence below by the sum of the single-site divergences conditional on $X_{V\setminus I}$, using subadditivity of entropy. Retain the terms at which $I\cap B_a(v)=\{v\}$. At those vertices one can condition just on the other spins in $B_a(v)$ for a lower bound by convexity, since \eqref{eq:9} depends only on neighbors. The event $I\cap B_a(v)=\{v\}$ has probability at least $\rho_{a,d}>0$ independent of the graph. Priorities strictly increasing by distance through radius $a$ suffice, so the reciprocal factorial of an upper bound for the ball size is a valid choice.

For a tree law $\mu$ let $J_{a,t}(\mu)$ be the side-averaged expected divergence of the conditional distribution of the root given the other spins in its radius-$a$ ball from \eqref{eq:9}. For realizing laws, the limit inferior pressure gain is at least $\rho_{a,d}J_{a,t}(\mu)$. To see this, keep only vertices with tree balls. Averaging over vertices of either side can only decrease the conditional divergence by convexity, and this quantity is continuous in the finite joint law, using the conditional entropy formula and positivity of \eqref{eq:9}.

More explicitly, if $\sigma_n^i$ denotes the finite law at round $i$ and $\mu_i$ its limiting tree law, for each fixed $k$ we have
\[
 \rho_{a,d}\sum_{i=0}^{k-1}J_{a,t}(\mu_i)
 \le\liminf_n\left(\Phi_t^{G_n}(\sigma_n^k)-\Phi_t^{G_n}(\sigma_n^0)\right)
 \le C'.
\]
The last bound is independent of $k$, by boundedness of the log weights and positivity of the base probabilities. Thus the defects are summable at every fixed $a$. Therefore every subsequential local limit as the number of rounds tends to infinity satisfies all finite-radius root conditional equations. Rerooting gives them at every vertex. Martingale convergence gives the single-site conditional equations given the whole complement. They imply the finite-volume Gibbs property. Upon conditioning on the exterior of any fixed finite set, the internal configurations with positive probability are closed under changing any one spin by strict positivity. Thus they have full support and their one-spin ratios are exactly the Gibbs ratios. This proves the requisite Gibbs conclusion directly. For the connection between free-energy dissipation and Gibbs limits
of Glauber dynamics, see Shriver \cite[Theorem~B]{shriver}. The
argument here works with discrete parallel updates on independent
sets and gives the needed assertion for the present graph sequences.

\section{Transporting the broadcast law}\label{sec:6}
\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:pressure}]

Fix the input graph sequence and an interval $[0,T]$ as above. Use a mesh of $m$ steps of length $h=T/m$ and a comparison sequence for that mesh. Pair the $k$th input graph with $C_{n_k}$, where $n_k$ is its shore size. In the diagonal argument below $n$ indexes these pairs, so repeated sizes cause no problem. We will realize $\nu_t$ simultaneously on the input and comparison sequences, with limit inferior pressures at least $-j C h^2$ after step $j$, where $t=jh$ and $C$ is independent of the mesh.

At $t=0$ independent base letters do this by local convergence and bounded dependence of ball statistics. Suppose we have the two realizations at $t$. Change only the interaction to $s=t+h$. The limiting pressure change on each sequence is
\[
 \frac d2\sum_{i,l}\eta_t(i,l)\log\frac{P_s(i,l)}{P_t(i,l)}
               =-\frac d2 D(\eta_t\|\eta_s)\ge-C h^2 .
\]
Indeed empirical edge laws converge to $\eta_t$, and the relative entropy is at most the chi-square divergence, quadratic in $h$ by the uniform positive lower bound on the table entries.

Choose $m$ large enough that $m C h^2<c/4$ with $c$ from \eqref{eq:6}. Perform the local updates at $s$. Every fixed number of rounds gives the same limiting tree law from both sequences and has at least the required pressure lower bound. By \eqref{eq:8} and Section~\ref{sec:5} every such tree law is within $\xi/2$ of $\nu_s$ at the specified radius. Take a subsequence of rounds tending to infinity with a local tree-law limit. It is Gibbs by Section~\ref{sec:5}. It is realizable on both sequences with the same pressure lower bound. Indeed, let $i_k$ be the subsequence of rounds. Choose strictly
increasing $N_k$ such that, on both sequences at all indices $n\ge N_k$,
the pressure after $i_k$ rounds is within $1/k$ of the asserted lower
bound or higher, and the ball laws through radius $k$ are within $1/k$
of their limits for round $i_k$ with probability at least $1-1/k$.
Use $i_k$ rounds for $N_k\le n<N_{k+1}$. For each fixed radius the
limits for round $i_k$ themselves converge to the desired limit.
This construction uses a common threshold for both graph sequences. No uniform mixing-time estimate is needed.

Now Lemma~\ref{lem:iso} on the comparison sequence identifies this limit as $\nu_s$. This proves the induction step on both sequences, including ones whose input graphs have no small-set sparsity property.

At the end the variational inequality gives
\[
         \liminf_n |V(G_n)|^{-1}\log Z_T(G_n)\ge -C T^2/m .
\]
The input sequence is fixed while the proof is valid for arbitrarily fine finite meshes. Let $m$ tend to infinity, then $T$ tend to one. The second passage is uniform in the graph because $\log P_T$ converges uniformly to $\log P$. Undoing the normalization proves \eqref{eq:pressure}.
\end{proof}

\section{Sharpness}\label{sec:7}
\begin{proof}[Proof of the equality assertion in Theorem~\ref{thm:pressure}]

At $t=1$ the nonpositive type exponent of Section~\ref{sec:4} still holds, even though the strict gap was used only for $t<1$. Thus there are locally tree-like comparison multigraphs with $\log t(G_n,P)\le o(n)$. They have $o(n)$ excess parallel copies. These can be removed by $o(n)$ switches. For one repeated edge $uv$ choose an edge $xy$ with $x$ on the side of $u$, avoiding the bounded sets that would make $uy$ or $xv$ already present. Remove one $uv$ and one $xy$ and insert $uy,xv$. The excess multiplicity strictly decreases and the degrees are unchanged. This preserves local tree-likeness since a switch affects a bounded number of balls at each fixed radius. Each switch changes the log count by a bounded amount for fixed positive weights, by termwise comparison. This gives simple sequences attaining equality in the limit, by the lower bound already proved.
\end{proof}

\section{A consequence for processes on trees}\label{sec:8}

We record a process consequence separately. For factors of iid on trees
and correlation restrictions on local algorithms, see
\cite{lyons,bsv}. Nam, Sly and Zhang \cite{nsz} construct an actual
factor for a range of Ising models beyond uniqueness. The conclusion
here is only weak approximation. We do not assert that the limiting
process is itself a factor.

\begin{corollary}\label{cor:fiid}
Suppose $P$ is a symmetric nonnegative Markov kernel on a finite probability space, with $\|P\|_{p\to d}=1$. Its stationary broadcast process on the ordinary $d$-regular tree is a weak limit of factors of iid. Here this means that finite-radius randomized rules using independent uniform marks at the vertices, and commuting with all tree automorphisms, can approximate the joint laws on any fixed balls arbitrarily well.

\end{corollary}
\begin{proof}
Run the proof for $t\le T<1$ on the comparison sequence alone. All strict positivity estimates hold there, including those on shell messages, since $P_t\ge1-T$. The starting tree process is iid. Each fixed number of heat-bath rounds is a finite-radius rule with fresh independent randomness, using neither colors nor side names in this symmetric case. Applying such a rule preserves the weak closure of the finite-radius laws, by continuity on each fixed ball. The subsequential limits in the mesh induction also lie in this closure. Hence $\nu_T$ does, and the finite-dimensional broadcast laws converge to $\nu_1$ as $T\uparrow1$. This last argument concerns the tree process only. Passing a \emph{log count} to a possibly vanishing kernel would require a separate justification.
\end{proof}

\subsection{How many local models are there?}

\begin{corollary}\label{cor:local}
Let $(G_n)$ be as in Theorem~\ref{thm:pressure}. Use two full-support probability laws and a possibly rectangular nonnegative Markov kernel $P$ with $s(P)=1$. Write $\eta(i,j)=\pi_L(i)\pi_R(j)P(i,j)$. Given any fixed radius and any positive tolerance, consider all spin configurations on $G_n$ whose two empirical ball laws are within that tolerance of the corresponding broadcast distributions, using the fixed edge colors. The limit inferior of the logarithm of their number, divided by the order of the graph, is at least
\begin{equation}\label{eq:10}
\frac d2\,H(\eta)
           -\frac{d-1}{2}\big(H(\pi_L)+H(\pi_R)\big),
\end{equation}
where $H$ is Shannon entropy in nats.

\end{corollary}
\begin{proof}
First work at $0\le t<1$. The induction of Section~\ref{sec:6}
starts directly at the specified $P$, without the positive-matrix
change of measure. On the interval ending at $t$, all interpolated
kernels have entries at least $1-t$, so the entire induction applies
even if $P$ is rectangular and has zeros. For every $\varepsilon>0$ the mesh proof produces laws realizing $\nu_t$ with limit inferior pressure at least $-\varepsilon$. All log terms in the pressure apart from the spin-law entropy have a limit determined by the one-vertex and one-edge statistics. In particular the limiting interaction energy per vertex is $(d/2)D(\eta_t\|\pi_L\otimes\pi_R)$. Rearranging gives the lower bound \eqref{eq:10} for the limit inferior spin-law entropy per vertex with $\eta_t$ instead of $\eta$, less $\varepsilon$. For $t$ close enough to one these laws give probability tending to one to the specified configurations. If $B$ is this event, $q=\sigma(B)$ and $M$ is the larger
alphabet size, the entropy chain rule gives
\[
 H(\sigma)\le \log 2+q\log |B|+(1-q)|V(G_n)|\log M .
\] Thus the log cardinality has the same lower bound per vertex. Send $\varepsilon$ to zero and $t$ to one by continuity of finite-alphabet entropy. This concerns approximate local statistics, so even when $\eta$ has zeros it does not require exact avoidance of the forbidden pairs.
\end{proof}

\appendix
\section{Changing interactions and forbidden pairs}\label{hard-sec:appendix}

This appendix extends Theorem~\ref{thm:pressure} to interactions with zero entries (forbidden pairs) and to sequences of varying kernels on arbitrary probability spaces. Throughout, fix an integer $d \ge 3$ and put $b = d - 1$ and $p = d/(d-1)$.

\subsection{A uniform lower bound and small-set sparsity}\label{hard-subsec:uniform}

For a bounded nonnegative measurable function $W \colon \Omega_L \times \Omega_R \to [0,\infty)$ on two probability spaces $(\Omega_L,\mu_L)$ and $(\Omega_R,\mu_R)$, define
\begin{equation}\label{hard-eq:norm}
s(W) = \sup_{\substack{\|f\|_p = \|h\|_p = 1 \\ f,h \ge 0}} \iint W(x,y) f(x) h(y)\,d\mu_L(x)\,d\mu_R(y),
\end{equation}
where all $L^p$ norms and integrals are taken with respect to the corresponding base probability laws. For a finite bipartite graph $G = (L \sqcup R, E)$ with designated bipartition $(L,R)$, the homomorphism integral is
\[
t(G,W) = \mathbb{E}\!\left[\prod_{\substack{uv \in E \\ u \in L,\, v \in R}} W(X_u,X_v)\right],
\]
where $(X_u)_{u \in L}$ and $(X_v)_{v \in R}$ are mutually independent random variables with $X_u \sim \mu_L$ and $X_v \sim \mu_R$, repetitions allowed. Recall that a sequence $(G_n)$ of $d$-regular graphs is \emph{locally tree-like} if for every fixed integer $j \ge 1$, the proportion of vertices whose radius-$j$ ball is a tree tends to $1$ as $n \to \infty$.

Consider the following additional hypothesis on the pattern graphs $(G_n)$. There exist fixed constants $C,a > 0$ such that, for every sufficiently large fixed integer $R$, eventually every vertex subset $S \subseteq V(G_n)$ of size $|S| \le e^{-C R^a}|V(G_n)|$ satisfies
\begin{equation}\tag{S}\label{hard-eq:S}
|E(G_n[S])| \le \left(1 + \frac{1}{4R}\right)|S|.
\end{equation}
The starting index beyond which \eqref{hard-eq:S} holds may depend on $R$. No condition is imposed at scales $R$ growing with $n$.

\begin{theorem}\label{hard-thm:uniform}
Suppose $(G_n)$ is a locally tree-like sequence of simple $d$-regular bipartite graphs with $|V(G_n)| \to \infty$. Let $(W_n)$ be a sequence of bounded nonnegative measurable interactions on varying probability spaces $(\Omega_{n,L},\mu_{n,L})$ and $(\Omega_{n,R},\mu_{n,R})$ such that $s(W_n) > 0$ and $\|W_n\|_\infty \le M s(W_n)$ for a fixed constant $M > 0$. If either
\begin{enumerate}
\item $W_n \ge c\,s(W_n)$ almost everywhere for some fixed $c > 0$, or
\item the sequence $(G_n)$ satisfies \eqref{hard-eq:S},
\end{enumerate}
then
\begin{equation}\label{hard-eq:main}
\liminf_{n\to\infty} \frac{t(G_n,W_n)^{1/|E(G_n)|}}{s(W_n)} \ge 1.
\end{equation}
\end{theorem}

In particular, case~(2) of Theorem~\ref{hard-thm:uniform} applies to arbitrary finite host graphs whose edge densities are bounded away from zero, even with varying numbers of vertices, provided the pattern graphs obey \eqref{hard-eq:S}. Indeed, for the $\{0,1\}$-valued adjacency kernel under uniform vertex measures, testing $f \equiv 1$ and $h \equiv 1$ gives $s(W) \ge \iint W$, while $\|W\|_\infty \le 1$. Thus a uniform exponential Sidorenko deficit along such a sequence requires host densities tending to zero. A ratio strictly below $1$ with only a subexponential loss lies outside the scope of \eqref{hard-eq:main}. Moreover, condition \eqref{hard-eq:S} does not follow from local tree-likeness in general.

\begin{proposition}\label{hard-prop:matching}
For every integer $d \ge 3$, there exists a locally tree-like sequence of simple $d$-regular bipartite graphs with $|V(G_n)| \to \infty$ satisfying \eqref{hard-eq:S} with $a = 1$ and a constant $C > 0$ depending only on $d$.
\end{proposition}

\begin{proof}
Consider the random matching ensemble of the main text: take $d$ independent uniform perfect matchings $M_1,\dots,M_d$ between two vertex shores $L$ and $R$ of size $n$, forming a $d$-regular bipartite multigraph $G$ on $|V| = 2n$ vertices.

Fix any integer $R \ge 1$, put $\kappa = 1/(4R)$, and set $\delta = e^{-CR}$ with $C = 4((d+3)\log 2 + 1)$, so $2\delta < 1$. If a set $S \subseteq L \sqcup R$ of size $s$ with $1 \le s \le \lfloor 2\delta n \rfloor$ satisfies $|E(G[S])| > (1+\kappa)s$, then some $\ell = \lfloor (1+\kappa)s \rfloor + 1$ of the at most $ds$ matching incidences leaving $S \cap L$ land in $S \cap R$. Sampling without replacement in each matching shows that any fixed choice of $\ell$ incidences lands in $S \cap R$ with probability at most $(|S \cap R|/n)^\ell \le (s/n)^\ell \le (s/n)^{(1+\kappa)s}$. Taking a union bound over all $\binom{2n}{s} \le (2en/s)^s$ sets $S$ and at most $2^{ds}$ choices of incidences yields
\[
\Pr\big(\exists\, S \text{ with } 1 \le |S| \le \delta |V|,\ |E(G[S])| > (1+\kappa)|S|\big)
\le \sum_{s=1}^{\lfloor 2\delta n \rfloor} \left(2^{d+1} e \left(\frac{s}{n}\right)^\kappa\right)^{\!s}.
\]
For $s \le 2\delta n$, our choice of $C$ gives $2^{d+1} e (s/n)^\kappa \le 2^{d+1} e (2 e^{-CR})^{1/(4R)} \le 2^{d+2} e^{1 - C/4} = 1/2$. Splitting the sum at $s = \lfloor \log n \rfloor$ (below which $(s/n)^\kappa \to 0$, and above which the terms are bounded by $2^{-s}$) shows that this failure probability tends to $0$ as $n \to \infty$ for every fixed $R \ge 1$. Likewise, for every fixed radius $j \ge 1$, exposing the radius-$j$ neighborhood of a vertex encounters a collision with probability $O_{j,d}(1/n)$, so by Markov's inequality the fraction of vertices with non-tree radius-$j$ balls converges to $0$ in probability.

To obtain simple graphs, we show that $G$ has no repeated edges with asymptotically positive probability. Expose $M_1,\dots,M_d$ successively. Conditional on $M_1,\dots,M_l$ being pairwise edge-disjoint ($1 \le l \le d-1$), their union $F$ is a simple $l$-regular bipartite graph with $ln$ edges. Let $X = |M_{l+1} \cap F|$ count collisions of the fresh uniform matching $M_{l+1}$ with $F$. For each fixed integer $j \ge 1$, an ordered $j$-tuple of edges of $F$ can simultaneously belong to $M_{l+1}$ if and only if the edges are pairwise vertex-disjoint. Each such $j$-tuple occurs in $M_{l+1}$ with probability $1/(n)_j$. Choosing the edges one by one, each previous edge eliminates at most $2l$ edges of $F$ sharing an endpoint, so the number of valid ordered $j$-tuples is $(ln)^j + O_{l,j}(n^{j-1})$, uniformly in $F$. Thus the $j$th factorial moment satisfies
\[
\mathbb{E}[(X)_j] = \frac{(ln)^j + O_{l,j}(n^{j-1})}{(n)_j} \to l^j
\]
uniformly in $F$. Writing $S_j = \mathbb{E}[(X)_j]/j!$, Bonferroni's inequalities give
\[
\sum_{j=0}^{2k-1} (-1)^j S_j \le \Pr(X = 0) \le \sum_{j=0}^{2k} (-1)^j S_j
\]
for every fixed integer $k \ge 1$. Letting $n \to \infty$ and then $k \to \infty$ yields $\Pr(X = 0) \to e^{-l}$ uniformly in $F$. Multiplying over $l = 1,\dots,d-1$ gives $\Pr(G \text{ is simple}) \to \exp(-\binom{d}{2}) > 0$.

Consequently, conditioning on simplicity preserves all events of probability $1 - o(1)$. For each integer $m \ge 1$, pick $n_m \ge m$ large enough that with positive probability a simple realization $G_m$ on $2n_m$ vertices has at most a $1/m$-fraction of vertices with non-tree radius-$m$ balls and satisfies \eqref{hard-eq:S} for every integer $1 \le R \le m$. This diagonal sequence $(G_m)$ has the stated properties.
\end{proof}

To see why the hypothesis is additional, let $(H_k)$ be a sequence of finite simple $d$-regular bipartite graphs whose girth tends to infinity, and form $G_k$ as the disjoint union of $m_k$ copies of $H_k$ with $m_k \to \infty$. Then $(G_k)$ is locally tree-like, yet for any fixed $C,a > 0$ and $R \ge 1$, once $1/m_k \le e^{-C R^a}$, a single component $S = V(H_k)$ has $|S| = |V(G_k)|/m_k \le e^{-C R^a}|V(G_k)|$ and $|E(G_k[S])| = \frac{d}{2}|S| \ge \frac{3}{2}|S| > (1 + 1/(4R))|S|$, violating \eqref{hard-eq:S}.

\subsection{Fixed finite interactions with zeros}\label{hard-subsec:finite}

We first prove \eqref{hard-eq:main} for a single finite nonnegative interaction under \eqref{hard-eq:S}.

\begin{proposition}\label{hard-prop:finite}
Let $A$ be a finite nonnegative matrix on finite alphabets $\mathcal{A}_L,\mathcal{A}_R$ with full-support probability laws $\mu_L,\mu_R$ and $s(A) > 0$. For every locally tree-like sequence $(G_n)$ of simple $d$-regular bipartite graphs with $|V(G_n)| \to \infty$ satisfying \eqref{hard-eq:S},
\[
\liminf_{n\to\infty} \frac{t(G_n,A)^{1/|E(G_n)|}}{s(A)} \ge 1.
\]
\end{proposition}

Before proving Proposition~\ref{hard-prop:finite}, we perform the variational normalization and establish two tree estimates. Since $\mathcal{A}_L$ and $\mathcal{A}_R$ are finite, the supremum defining $s(A)$ is attained by a pair of nonnegative functions $(f,h)$ with $\|f\|_{L^p(\mu_L)} = \|h\|_{L^p(\mu_R)} = 1$. Let $\mathcal{X} = \{i \in \mathcal{A}_L : f(i) > 0\}$ and $\mathcal{Y} = \{j \in \mathcal{A}_R : h(j) > 0\}$ be their positive supports, which are nonempty. Writing $(Ah)(i) = \sum_j \mu_R(j) A(i,j) h(j)$ and $(A^* f)(j) = \sum_i \mu_L(i) A(i,j) f(i)$, H\"older's inequality with conjugate exponents $p$ and $d$ together with $L^p$--$L^d$ duality gives $s(A) = \langle f, Ah \rangle_{\mu_L} \le \|f\|_p \|Ah\|_d \le s(A)$, so equality holds in H\"older's inequality. Since $d(p-1) = p$, it follows that $Ah = s(A) f^{p-1}$ on $\mathcal{A}_L$ and symmetrically $A^* f = s(A) h^{p-1}$ on $\mathcal{A}_R$.

Define full-support probability laws $\pi_L$ on $\mathcal{X}$ and $\pi_R$ on $\mathcal{Y}$ by $\pi_L(i) = \mu_L(i) f(i)^p$ and $\pi_R(j) = \mu_R(j) h(j)^p$, and define the nonnegative kernel
\[
P(i,j) = \frac{A(i,j)}{s(A) f(i)^{p-1} h(j)^{p-1}} \qquad (i \in \mathcal{X},\ j \in \mathcal{Y}).
\]
The H\"older equality equations imply that $P$ is a Markov kernel in both directions: $\sum_{j \in \mathcal{Y}} \pi_R(j) P(i,j) = 1$ for all $i \in \mathcal{X}$ and $\sum_{i \in \mathcal{X}} \pi_L(i) P(i,j) = 1$ for all $j \in \mathcal{Y}$. Testing $A$ with $fu$ and $hv$ (extended by zero outside $\mathcal{X}$ and $\mathcal{Y}$) gives $s(P) = 1$ with respect to $(\pi_L,\pi_R)$. For any $d$-regular bipartite graph $G = (L \sqcup R, E)$, dropping assignments outside $\mathcal{X}^L \times \mathcal{Y}^R$ and using $d(p-1) = p$ yields
\begin{equation}\label{hard-eq:drop}
t(G,A) \ge s(A)^{|E(G)|}\,t(G,P).
\end{equation}
Let $H_P$ be the bipartite support graph on $\mathcal{X} \sqcup \mathcal{Y}$ with edge set $\{(i,j) \in \mathcal{X} \times \mathcal{Y} : P(i,j) > 0\}$. Then $H_P$ is connected: every vertex has degree at least $1$ by the Markov property, and any proper connected component $(S_L,S_R)$ has equal positive masses
\[
w = \pi_L(S_L) = \sum_{i \in S_L,\, j \in S_R} \pi_L(i)\pi_R(j) P(i,j) = \pi_R(S_R) \in (0,1).
\]
Testing $s(P)$ with $w^{-1/p}\mathbf{1}_{S_L}$ and $w^{-1/p}\mathbf{1}_{S_R}$ would yield $w^{1 - 2/p} > 1$ (since $d \ge 3$ implies $p \le 3/2 < 2$), contradicting $s(P) = 1$.

\begin{lemma}[Strict information loss]\label{hard-lem:ent}
For the normalized Markov kernel $P$ above, there exists a constant $c_* < 1/b$ such that
\begin{equation}\label{hard-eq:ent}
\operatorname{Ent}(Pu) \le c_* \operatorname{Ent}(u) \qquad \text{and} \qquad \operatorname{Ent}(P^* w) \le c_* \operatorname{Ent}(w)
\end{equation}
for all probability densities $u$ on $(\mathcal{Y},\pi_R)$ and $w$ on $(\mathcal{X},\pi_L)$, where $\operatorname{Ent}(u) = \int u \log u$ with $0 \log 0 = 0$.
\end{lemma}

\begin{proof}
We prove the first bound in \eqref{hard-eq:ent}; the second is identical by symmetry, and we then take the larger of the two constants. If $|\mathcal{Y}| = 1$, then $u \equiv 1$ is the only probability density and \eqref{hard-eq:ent} holds with $c_* = 0$. Assume therefore that $|\mathcal{Y}| \ge 2$, and let $\Delta = \{u \ge 0 : \int u\,d\pi_R = 1\}$ be the compact probability simplex on $(\mathcal{Y},\pi_R)$.

We first show that $\operatorname{Ent}(Pu) < b^{-1}\operatorname{Ent}(u)$ for every $u \in \Delta \setminus \{1\}$. If $Pu$ is constant, then $Pu \equiv 1$ and $\operatorname{Ent}(Pu) = 0 < b^{-1}\operatorname{Ent}(u)$. Suppose $Pu$ is nonconstant, and set $g(i) = \log((Pu)(i)) \in [-\infty,\infty)$ for $i \in \mathcal{X}$, with $\log 0 = -\infty$ and $e^{-\infty} = 0$. For each $j \in \mathcal{Y}$, write $N(j) = \{i \in \mathcal{X} : P(i,j) > 0\}$ and define
\[
(P^* g)(j) = \sum_{i \in N(j)} \pi_L(i) P(i,j) g(i) \in [-\infty,\infty),
\]
noting that $\nu_j(i) = \pi_L(i) P(i,j)$ is a probability measure supported on $N(j)$. We claim that for every $j \in \mathcal{Y}$,
\[
e^{(d/p)(P^* g)(j)} \le \big((P^* e^{g/p})(j)\big)^d,
\]
with equality if and only if $Pu$ is constant on $N(j)$. Indeed, if $Pu > 0$ on all of $N(j)$, then $g$ is finite on $N(j)$ and strict convexity of $x \mapsto e^{x/p}$ yields $e^{(1/p)(P^* g)(j)} \le (P^* e^{g/p})(j)$ with equality only when $Pu$ is constant on $N(j)$; raising both sides to the power $d$ preserves the inequality and its strictness. If $Pu = 0$ on all of $N(j)$, both sides vanish. If $N(j)$ contains both a zero and a positive value of $Pu$, then $(P^* g)(j) = -\infty$ so the left-hand side is $0$, whereas the right-hand side is strictly positive.

Integrating with respect to $\pi_R$ (which has full support), and noting that $\|P^*\|_{L^p \to L^d} = s(P) = 1$ and $\int e^g\,d\pi_L = \int Pu\,d\pi_L = 1$ (so $\|e^{g/p}\|_p = 1$), we obtain
\[
Z := \int e^{(d/p) P^* g}\,d\pi_R \le \int (P^* e^{g/p})^d\,d\pi_R \le \left(\int e^g\,d\pi_L\right)^{d/p} = 1.
\]
Here the first inequality is strict: equality would force $Pu$ to be constant on $N(j)$ for every $j \in \mathcal{Y}$, and because $H_P$ is connected and bipartite, any two states in $\mathcal{X}$ are joined by an even-length path in $H_P$, forcing $Pu$ to be constant on $\mathcal{X}$. Thus $Z < 1$.

Moreover, for every $j \in \operatorname{supp}(u)$ and every $i \in N(j)$ we have $(Pu)(i) \ge \pi_R(j) P(i,j) u(j) > 0$, so $(P^* g)(j)$ is finite on $\operatorname{supp}(u)$. In particular $Z > 0$, and $q = Z^{-1} e^{(d/p) P^* g}$ is a probability density on $(\mathcal{Y},\pi_R)$ strictly positive on $\operatorname{supp}(u)$. By nonnegativity of relative entropy $D(u \| q) \ge 0$ (the entropy variational formula with test function $(d/p) P^* g$),
\[
\frac{d}{p}\sum_{j \in \operatorname{supp}(u)} \pi_R(j) u(j) (P^* g)(j) \le \operatorname{Ent}(u) + \log Z < \operatorname{Ent}(u).
\]
Expanding $(P^* g)(j)$ and interchanging the finite sums identifies the left-hand sum with $\sum_{i : (Pu)(i) > 0} \pi_L(i) (Pu)(i) \log((Pu)(i)) = \operatorname{Ent}(Pu)$. Multiplying by $p/d = 1/b$ gives $\operatorname{Ent}(Pu) < b^{-1}\operatorname{Ent}(u)$.

Near $u = 1$, write $u = 1 + v$ with $\int v\,d\pi_R = 0$ and $v \ne 0$. Expanding $(1+x)\log(1+x) = x + \frac{1}{2}x^2 + o(x^2)$ yields $\operatorname{Ent}(1+v) = \frac{1}{2}\|v\|_2^2 + o(\|v\|_2^2)$ and $\operatorname{Ent}(1+Pv) = \frac{1}{2}\|Pv\|_2^2 + o(\|v\|_2^2)$ as $v \to 0$. By Lemma~\ref{lem:contract} at $t = 1$ (whose proof from $\|P(1+\varepsilon v)\|_d \le \|1+\varepsilon v\|_p$ requires only that $1+\varepsilon v$ and $1+\varepsilon Pv$ remain positive for small $|\varepsilon|$, and therefore holds equally for nonnegative $P$), we have $\|Pv\|_2 \le b^{-1}\|v\|_2$. Consequently,
\[
\limsup_{u \to 1} \frac{\operatorname{Ent}(Pu)}{\operatorname{Ent}(u)} \le \frac{1}{b^2} < \frac{1}{b},
\]
since $b = d-1 \ge 2$. Therefore the continuous ratio $u \mapsto \operatorname{Ent}(Pu)/\operatorname{Ent}(u)$ is strictly bounded away from $1/b$ on an open neighborhood of $1$ in $\Delta$, and attains a maximum strictly below $1/b$ on the compact complement. This proves \eqref{hard-eq:ent}.
\end{proof}

\begin{lemma}[Doubly exponential decay of branch failures]\label{hard-lem:branch}
Consider the stationary $P$-broadcast on the $d$-regular bipartite tree $\mathbb{T}_d$. For an edge directed from $v$ to its parent $u$, let $T_{v \to u}$ be the $b$-ary branch rooted at $v$ away from $u$. Say that $T_{v \to u}$ \emph{fails at depth $r \ge 0$} if, with the spins on level $r$ of $T_{v \to u}$ held fixed, some spin in the parent's alphabet admits no assignment of spins on levels $0,\dots,r-1$ making every edge of $T_{v \to u}$ up to level $r$ and the parent edge $uv$ legal (positive $P$-entry); for $r = 0$, the spin at $v$ itself is fixed. Let $p_r$ be the maximum conditional probability of failure at depth $r$ over both shores and all parent spins. Then there exist constants $D \ge 1$ and $c_0 > 0$ depending only on $P$ such that $p_r \le \exp(-c_0 2^{r/D})$ for all sufficiently large $r$.
\end{lemma}

\begin{proof}
Let $Z_r$ denote the spin configuration on the depth-$r$ shell of $T_{v \to u}$. Conditional on $Z_r = z$ (which has positive probability almost surely), the posterior density of the parent spin $X_u$ relative to its base law $\pi_u$ is
\[
q_z(i) = \frac{\Pr(X_u = i \mid Z_r = z)}{\pi_u(i)} = \frac{\Pr(Z_r = z \mid X_u = i)}{\Pr(Z_r = z)}.
\]
Since $\pi_L$ and $\pi_R$ have full support, $\Pr(Z_r = z \mid X_u = i) = 0$ if and only if no legal filling of levels $0,\dots,r-1$ extends $X_u = i$ to $z$. Thus $T_{v \to u}$ fails at depth $r$ if and only if $q_z$ has a zero entry. (In particular, if the parent's alphabet has size $1$, failure is impossible and the corresponding probability is $0$.)

Let $\rho_z$ be the posterior density of $X_v$ given $Z_r = z$. By the tree Markov property, $q_z = P\rho_z$ (or $P^*\rho_z$, according to shore). Taking expectations in Lemma~\ref{hard-lem:ent} gives $I(X_u; Z_r) = \mathbb{E}[\operatorname{Ent}(q_{Z_r})] \le c_* \mathbb{E}[\operatorname{Ent}(\rho_{Z_r})] = c_* I(X_v; Z_r)$. At depth $r+1$, the depth-$r$ shells $Z_{r+1}^{(1)},\dots,Z_{r+1}^{(b)}$ of the $b$ child branches of $v$ are conditionally independent given $X_v$, so subadditivity of Shannon entropy yields
\[
I(X_v; Z_{r+1}) = H(Z_{r+1}) - \sum_{k=1}^b H(Z_{r+1}^{(k)} \mid X_v) \le \sum_{k=1}^b I(X_v; Z_{r+1}^{(k)}).
\]
Induction from $r = 0$ gives $I(X_u; Z_r) \le c_*(b c_*)^r \max\{H(\pi_L),H(\pi_R)\}$, which tends to $0$ geometrically because $b c_* < 1$. Whenever a probability density $q$ on a shore of size at least $2$ vanishes at a state $i_0$, Jensen's inequality on the remaining states gives $\operatorname{Ent}(q) \ge -\log(1 - \pi_u(i_0)) \ge -\log(1 - \pi_{\min}) > 0$, where $\pi_{\min} = \min(\min_i \pi_L(i), \min_j \pi_R(j)) > 0$. By Markov's inequality, the unconditional failure probability tends to $0$, and dividing by $\pi_{\min}$ gives $p_r \to 0$ as $r \to \infty$.

Observe also that failures are nonincreasing in $r$ on every legal sample: a legal filling to depth $r$ extends to depth $r' > r$ by retaining the sampled spins on levels $r,\dots,r'-1$. In particular, $p_r$ is nonincreasing in $r$.

To upgrade the decay to doubly exponential, let $S_r(v \to u)$ denote the set of parent spins admitting a legal filling of $T_{v \to u}$ to its depth-$r$ shell, and for any subset $A$ of a shore let $N(A)$ be its neighborhood in the bipartite support graph $H_P$. For every $r \ge 0$, if $v_1,\dots,v_b$ are the children of $v$ in $T_{v \to u}$, then
\[
S_{r+1}(v \to u) = N\!\left(\bigcap_{k=1}^b S_r(v_k \to v)\right).
\]
On any legal sample, the actual spin $X_v$ belongs to $\bigcap_{k=1}^b S_r(v_k \to v)$, which is therefore nonempty. If no child $v_k$ fails at depth $r$, then the intersection is the full shore of $v$ and $S_{r+1}(v \to u)$ is the full shore of $u$. If exactly one child $v_{k_0}$ fails at depth $r$, then $S_{r+1}(v \to u) = N(S_r(v_{k_0} \to v))$.

Put $D = \max\{1,\operatorname{diam}(H_P)\}$. Because $H_P$ is connected and bipartite with nonempty shores, every vertex has degree at least $1$, and for every vertex $x$ of $H_P$ and every vertex $y$ on the shore at distance of the same parity as $D$ from $x$ (the same shore if $D$ is even, the opposite shore if $D$ is odd), a shortest path from $x$ to $y$ has length $\ell \le \operatorname{diam}(H_P) \le D$ with $\ell \equiv D \pmod 2$. Appending $(D - \ell)/2$ back-and-forth traversals of an incident edge shows that $N^D(A_0)$ equals the entire appropriate shore for every nonempty subset $A_0$ of either shore.

Now suppose $T_{v \to u}$ fails at depth $r + D$ on a legal sample. Trace downward from $v_0 = v$: if no vertex $v_j$ at levels $j = 0,\dots,D-1$ has at least two children failing at depth $r + D - 1 - j$, then each $v_j$ has a unique child $v_{j+1}$ failing at depth $r + D - 1 - j$, whence $S_{r+D}(v \to u) = N^D(S_r(v_D \to v_{D-1}))$. Since $X_{v_{D-1}} \in S_r(v_D \to v_{D-1}) \ne \emptyset$, this fills the entire shore of $u$, contradicting failure. Hence some vertex $w$ in levels $0,\dots,D-1$ of $T_{v \to u}$ has two distinct children $w',w''$ whose branches fail at depth at least $r$, and therefore at depth $r$ by monotonicity.

Fix such a vertex $w$ and an unordered pair $\{w',w''\}$ of its children. By the tree Markov property, conditional on $X_w$, the two subtrees $T_{w' \to w}$ and $T_{w'' \to w}$ are independent of each other and of $X_u$. Conditioning on $X_w$ and averaging therefore shows that
\[
\Pr\big(T_{w' \to w} \text{ and } T_{w'' \to w} \text{ both fail at depth } r \mid X_u = i\big) \le p_r^2.
\]
Taking a union bound over all $C_0 = \binom{b}{2}\sum_{j=0}^{D-1} b^j \ge 1$ choices of $(w,\{w',w''\})$ yields
\begin{equation}\label{hard-eq:recurrence}
p_{r+D} \le C_0 p_r^2 \qquad (r \ge 0).
\end{equation}
Since $p_r \to 0$, pick $r_0 \ge 0$ with $C_0 p_{r_0} \le 1/2$. For any $r \ge r_0$, write $r = r_0 + kD + s$ with integer $k = \lfloor (r - r_0)/D \rfloor \ge 0$ and $0 \le s < D$. By monotonicity $C_0 p_{r_0 + s} \le C_0 p_{r_0} \le 1/2$, and iterating \eqref{hard-eq:recurrence} gives
\[
p_r \le C_0 p_r \le (C_0 p_{r_0 + s})^{2^k} \le 2^{-2^k} \le \exp(-c_0 2^{r/D})
\]
with $c_0 = (\log 2)\, 2^{-1 - r_0/D} > 0$, using $C_0 \ge 1$ and $k \ge (r - r_0)/D - 1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{hard-prop:finite}]
By \eqref{hard-eq:drop} and $|E(G_n)| = \frac{d}{2}|V(G_n)|$, it suffices to prove
\[
       \liminf_{n\to\infty} |V(G_n)|^{-1}\log t(G_n,P) \ge 0.
\]
Write $N = |V(G_n)|$ and $B_j = 1 + d\sum_{i=0}^{j-1} b^i$ for the size of a radius-$j$ ball in $\mathbb{T}_d$. Endow each finite $d$-regular bipartite graph $G_n$ with a proper $d$-edge-coloring, and let $\eta(i,j) = \pi_L(i)\pi_R(j)P(i,j)$ be the edge law of the stationary $P$-broadcast $\nu_1$.

Fix $\varepsilon > 0$ and a large integer $R \ge 2$ for which \eqref{hard-eq:S} holds eventually. Put $r = R - 1$ and define the seed density allowance
\[
u_R = \frac{e^{-C R^a}}{100 R B_R^2}.
\]
Under $\nu_1$, a root vertex is incident to $2d$ directed branches, each failing at depth $r$ with probability at most $p_{R-1}$, while forbidden edges and non-tree balls have probability $0$. By Lemma~\ref{hard-lem:branch}, $2d p_{R-1} \le 2d \exp(-c_0 2^{(R-1)/D})$ decays doubly exponentially in $R$, whereas $\log(1/u_R)=O(R^a+R)$ since $B_R = O(b^R)$. Choosing $R$ sufficiently large ensures both $2d p_{R-1} \le u_R/2$ and $\tau_R := 8 R B_R u_R = \frac{2}{25} e^{-C R^a}/B_R \le 1/2$.

For any spin configuration $x \in \mathcal{X}^{L_n} \times \mathcal{Y}^{R_n}$ on $G_n$, define its \emph{seed set} $S_0(x) \subseteq V(G_n)$ to consist of:
\begin{itemize}
\item all endpoints of forbidden edges (edges $uv$ with $P(x_u,x_v) = 0$) and all endpoints of directed edges $v \to u$ failing the radius-$r$ branch test, where the tree rule of Lemma~\ref{hard-lem:branch} is applied at depth $r$ whenever $B_R(u)$ (which contains $T_{v \to u}$) is a tree and $v \to u$ is marked as failing otherwise;
\item all vertices whose radius-$(3R+3)$ ball in $G_n$ is not a tree.
\end{itemize}
Membership of a vertex in $S_0(x)$ is determined by its rooted spin-marked radius-$(3R+3)$ ball, and under $\nu_1$ the root belongs to the seed set with probability at most $2d p_{R-1} \le u_R/2$. Set $\delta_0 = \min\{u_R/2, \varepsilon\}$, and let $\mathcal{C}_n$ be the set of configurations on $G_n$ whose empirical edge-colored, spin-marked radius-$(3R+3)$ ball distributions on both shores lie within total variation distance $\delta_0$ of those of $\nu_1$. For every $x \in \mathcal{C}_n$:
\begin{enumerate}
\item $|S_0(x)| \le (2d p_{R-1} + \delta_0)N \le u_R N$;
\item the empirical vertex laws on $L_n$ and $R_n$ lie within total variation $\varepsilon$ of $\pi_L$ and $\pi_R$, respectively, and the uncolored empirical edge law (with shores distinguished, obtained by averaging the $d$ color marginals) lies within total variation $\varepsilon$ of $\eta$.
\end{enumerate}
By Corollary~\ref{cor:local} (which requires only local tree-likeness and handles nonnegative $P$ with zeros),
\begin{equation}\label{hard-eq:sigma}
\liminf_{n\to\infty} \frac{1}{N} \log |\mathcal{C}_n|
\ge \Sigma := \frac{d}{2}H(\eta) - \frac{d-1}{2}\big(H(\pi_L) + H(\pi_R)\big),
\end{equation}
where $H$ denotes Shannon entropy in nats.

Take $n$ large enough that \eqref{hard-eq:S} applies to $G_n$ at scale $R$ and $2R \le \frac{1}{2} e^{-C R^a} N$. Fix $x \in \mathcal{C}_n$, and close $S_0 = S_0(x)$ iteratively under filling the interiors of simple paths of length at most $2R$ whose endpoints already lie in the current set. Splitting any such path at vertices already included, each step adds $k$ new internal vertices with $1 \le k \le 2R - 1$ and at least $k+1$ new spanned edges. Since $(k+1)/k > 1 + 1/(2R)$, any closure stage $U_t$ of size $s = |U_t|$ spans at least $(1 + 1/(2R))(s - u_R N)$ edges. Whenever $s \le e^{-C R^a} N$, hypothesis \eqref{hard-eq:S} yields
\[
\left(1 + \frac{1}{2R}\right)(s - u_R N) \le |E(G_n[U_t])| \le \left(1 + \frac{1}{4R}\right)s,
\]
whence $s/(4R) \le (1 + 1/(2R)) u_R N \le 2 u_R N$. Therefore $s \le 8 R u_R N$, which equals $\frac{2}{25} B_R^{-2} e^{-C R^a} N < \frac{1}{2} e^{-C R^a} N$. Initially $|S_0| \le u_R N < \frac{1}{2} e^{-C R^a} N$, and a first stage crossing $\frac{1}{2} e^{-C R^a} N$ would still have size less than $\frac{1}{2} e^{-C R^a} N + 2R \le e^{-C R^a} N$, contradicting the bound just proved. Hence the closure terminates at a set $U = U(x) \supseteq S_0$ of size $|U| \le 8 R u_R N$.

We now repair $x$ to a legal configuration $y = \Phi(x)$ as follows. Each vertex outside $U$ has at most one neighbor in $U$, since
two would give a two-edge path with interior outside the closed set.
Fix one legal pair $(i_0,j_0) \in \mathcal{X} \times \mathcal{Y}$ with $P(i_0,j_0) > 0$, and set $y_u = i_0$ for $u \in U \cap L_n$ and $y_u = j_0$ for $u \in U \cap R_n$. Next consider every boundary edge $uv \in E(G_n)$ with $u \in U$ and $v \notin U$, and let $T_{v \to u}$ be the depth-$r$ branch rooted at $v$ away from $u$. Since $v \notin U \supseteq S_0$, its radius-$(3R+3)$ ball $B_{3R+3}(v)$ is a tree (so $T_{v \to u}$ is a $b$-ary tree of depth $r = R-1$) and $T_{v \to u}$ passed the radius-$r$ branch test. We verify three geometric properties:
\begin{itemize}
\item $V(T_{v \to u}) \cap U = \emptyset$. Otherwise, let $w'$ be the first vertex of $U$ along the path in $T_{v \to u}$ from $v$ to an intersection point, and prepend $uv$. This produces a walk of length at most $r + 1 = R$ from $u$ to $w'$ whose internal vertices lie outside $U$. If $w' = u$, it is a cycle of length at most $R$ inside $B_{3R+3}(v)$; if $w' \ne u$, it is a simple path of length at most $R \le 2R$ contradicting closure of $U$.
\item For any two distinct boundary edges $u_1 v_1$ and $u_2 v_2$ ($u_1,u_2 \in U$, $v_1,v_2 \notin U$), the branches $T_{v_1 \to u_1}$ and $T_{v_2 \to u_2}$ are vertex-disjoint. Indeed, $v_1 = v_2$ with $u_1 \ne u_2$ would give the length-$2$ path $u_1 v_1 u_2$ contradicting closure of $U$, and $G_n$ is simple, so $v_1 \ne v_2$. If the branches met, follow the path in $T_{v_1 \to u_1}$ from $v_1$ to its first vertex $w$ in $V(T_{v_2 \to u_2})$, then follow the path in $T_{v_2 \to u_2}$ from $w$ to $v_2$, and attach $u_1 v_1$ and $v_2 u_2$. The resulting walk has distinct internal vertices outside $U$ and length at most $2r + 2 = 2R$. If $u_1 \ne u_2$, this contradicts closure of $U$; if $u_1 = u_2$, it is a simple cycle of length at most $2R$ through $v_1$ inside $B_{3R+3}(v_1)$, contradicting that $B_{3R+3}(v_1)$ is a tree.
\item In particular, no frozen leaf (level-$r$ vertex) $w$ of $T_{v \to u}$ is adjacent to any vertex $u' \in U$, since $u'w$ would then be a distinct boundary edge whose branch $T_{w \to u'}$ meets $T_{v \to u}$ at $w$.
\end{itemize}
Because $T_{v \to u}$ passed the radius-$r$ test, we can choose a legal assignment of spins on its interior $I_{v \to u}$ (levels $0,\dots,r-1$) compatible with the new spin $y_u$ at $u$ and the original spins $x_w$ on its frozen leaves $F_{v \to u}$ (level $r$). Leave all vertices outside $U \cup \bigcup_{uv} I_{v \to u}$ unchanged. By the disjointness properties above, no vertex is reassigned twice and no frozen leaf is modified. Moreover, every edge $ab \in E(G_n)$ is legal under $y$: if $a,b \in U$, it carries $(i_0,j_0)$; if $ab$ is a boundary edge, it is legal by the branch filling; if $a \in I_{v \to u}$ and $b \notin U$, then $a$ has distance at most $r - 1$ from $v$ in the tree $B_{3R+3}(v)$ so $ab$ is an edge of $T_{v \to u}$, legal by the filling; and if neither endpoint was modified, then $a \notin U \supseteq S_0$ so $ab$ was already legal in $x$.

Every modified vertex lies within distance $r = R - 1$ of $U$, so at most $|U| B_R \le 8 R B_R u_R N = \tau_R N$ vertices change spin. Let $m = \max\{|\mathcal{X}|,|\mathcal{Y}|\}$. Any repaired configuration $y \in \Phi(\mathcal{C}_n)$ has at most
\[
M_N = \sum_{i=0}^{\lfloor \tau_R N \rfloor} \binom{N}{i} m^i \le m^{\tau_R N} \sum_{i=0}^{\lfloor \tau_R N \rfloor} \binom{N}{i} \le m^{\tau_R N} e^{N h_2(\tau_R)}
\]
preimages in $\mathcal{C}_n$, where $h_2(\tau) = -\tau \log \tau - (1-\tau)\log(1-\tau)$ is the binary entropy (using $\tau_R \le 1/2$, so $1 = (\tau_R + (1-\tau_R))^N \ge \sum_{i \le \tau_R N} \binom{N}{i} e^{-N h_2(\tau_R)}$). Thus $N^{-1}\log M_N \le h_2(\tau_R) + \tau_R \log m$.

Changing at most $\tau_R N$ vertices alters at most $\tau_R N$ vertices on each shore (of size $N/2$) and at most $d\tau_R N$ edges (out of $\frac{d}{2}N$ edges), changing the empirical vertex and edge laws by at most $2\tau_R$ in total variation. Hence every $y \in \Phi(\mathcal{C}_n)$ has empirical vertex laws within $\varepsilon + 2\tau_R$ of $\pi_L,\pi_R$, and empirical edge law supported on $\{(i,j) : P(i,j) > 0\}$ and within $\varepsilon + 2\tau_R$ of $\eta$. Writing $w(y) = \prod_{u \in L_n}\pi_L(y_u)\prod_{v \in R_n}\pi_R(y_v)\prod_{uv \in E(G_n)} P(y_u,y_v)$ for the weight of $y$ in $t(G_n,P)$, and noting that $\log \pi_L$, $\log \pi_R$, and $\log P$ are bounded on their supports for fixed $P$, we obtain
\begin{align*}
\frac{1}{N}\log w(y)
&= -\frac{1}{2}\big(H(\pi_L) + H(\pi_R)\big)
   + \frac{d}{2}\sum_{P(i,j) > 0} \eta(i,j)\log P(i,j) \\
&\quad + O_P(\varepsilon + \tau_R)
= -\Sigma + O_P(\varepsilon + \tau_R),
\end{align*}
where the last equality substitutes $\log P(i,j) = \log\eta(i,j) - \log\pi_L(i) - \log\pi_R(j)$ and uses that $\eta$ has marginals $\pi_L$ and $\pi_R$. Summing over $y \in \Phi(\mathcal{C}_n)$ and using $|\Phi(\mathcal{C}_n)| \ge |\mathcal{C}_n|/M_N$ gives
\[
\frac{1}{N}\log t(G_n,P) \ge \frac{1}{N}\log |\mathcal{C}_n| - h_2(\tau_R) - \tau_R \log m - \Sigma - O_P(\varepsilon + \tau_R).
\]
Taking $\liminf_{n\to\infty}$ and applying \eqref{hard-eq:sigma} cancels $\Sigma$:
\[
\liminf_{n\to\infty} \frac{1}{N}\log t(G_n,P) \ge -h_2(\tau_R) - \tau_R \log m - O_P(\varepsilon + \tau_R).
\]
Letting $\varepsilon \downarrow 0$ and then $R \to \infty$ (so $\tau_R \to 0$) yields
\[
\liminf_{n\to\infty} \frac{1}{N}\log t(G_n,P) \ge 0. \qedhere
\]
\end{proof}

\subsection{Varying alphabets and weights}\label{hard-subsec:varying}

We now pass from fixed finite matrices to arbitrary varying kernels. By homogeneity of \eqref{hard-eq:main}, we may normalize each interaction so that $s(W) = 1$, whence $0 \le W \le M$ almost everywhere (and $W \ge c$ almost everywhere in case~(1)). Modifying $W$ on a $(\mu_L \otimes \mu_R)$-null set alters neither $s(W)$ nor $t(G,W)$ (since $t(G,W)$ integrates over a finite product of copies of $\mu_L$ and $\mu_R$), so we may assume $0 \le W(x,y) \le M$ everywhere (and $W(x,y) \ge c$ everywhere in case~(1)). Note that $1 = s(W) \le \|W\|_\infty \le M$, and in case~(1) also $c \le \iint W \le s(W) = 1 \le M$.

For a bounded measurable function $F$ on a product probability space $(X \times Y, \nu_X \otimes \nu_Y)$, define its rectangle cut norm by
\[
\|F\|_\square = \sup_{S \subseteq X,\, T \subseteq Y} \left|\int_{S \times T} F(x,y)\,d\nu_X(x)\,d\nu_Y(y)\right|,
\]
where the supremum runs over all measurable sets $S,T$. On a positive-measure product block $P_i \times Q_j \subseteq \Omega_L \times \Omega_R$, write $\|F\|_{\square, P_i \times Q_j}$ for the cut norm with respect to the conditional product probability $(\mu_L|_{P_i}/\mu_L(P_i)) \otimes (\mu_R|_{Q_j}/\mu_R(Q_j))$.

\begin{lemma}[Partition and norm control]\label{hard-lem:partition}
Let $W \colon \Omega_L \times \Omega_R \to [0,M]$ be measurable with $s(W) = 1$, and let $\epsilon > 0$. There exists an integer $N_0 = N_0(\epsilon,M)$, independent of the spaces and of $W$, such that $(\Omega_L,\mu_L)$ and $(\Omega_R,\mu_R)$ admit finite measurable partitions $\mathcal{P} = \{P_1,\dots,P_r\}$ and $\mathcal{Q} = \{Q_1,\dots,Q_s\}$ (up to null sets) with $r,s \le N_0$ and positive masses $\alpha_i = \mu_L(P_i)$, $\beta_j = \mu_R(Q_j)$ such that the set of bad pairs
\[
\mathcal{B} = \big\{(i,j) : \|W - \bar{W}_{ij}\|_{\square, P_i \times Q_j} > \epsilon\big\},
\qquad \bar{W}_{ij} = \frac{1}{\alpha_i \beta_j}\int_{P_i \times Q_j} W\,d\mu_L\,d\mu_R,
\]
satisfies $\sum_{(i,j) \in \mathcal{B}} \alpha_i \beta_j \le \epsilon$.

Moreover, for any $\gamma > 0$, define the step kernel $U$ on $\Omega_L \times \Omega_R$ by $U = U_{ij}$ on $P_i \times Q_j$, where $U_{ij} = \bar{W}_{ij}$ if $(i,j) \notin \mathcal{B}$ and $\bar{W}_{ij} \ge \gamma$, and $U_{ij} = 0$ otherwise. Then
\begin{equation}\label{hard-eq:cut}
\|W - U\|_\square \le (1 + M)\epsilon + \gamma,
\end{equation}
and for every $K > 0$,
\begin{equation}\label{hard-eq:s-lower}
s(U) \ge 1 - K^2\big((1+M)\epsilon + \gamma\big) - 2M K^{1-p}.
\end{equation}
If $W \ge c > 0$ everywhere and $U$ instead retains all block means $U_{ij} = \bar{W}_{ij}$ on every pair (including bad pairs), then $c \le U \le M$ everywhere and \eqref{hard-eq:cut}--\eqref{hard-eq:s-lower} hold with $\gamma = 0$. In both constructions, $s(U)$ and $t(G,U)$ agree with the corresponding quantities for the finite matrix $(U_{ij})$ with laws $\alpha,\beta$.
\end{lemma}

\begin{proof}
Start with the trivial partitions $\mathcal{P}_0 = \{\Omega_L\}$ and $\mathcal{Q}_0 = \{\Omega_R\}$. Given partitions $\mathcal{P}_t,\mathcal{Q}_t$ with block-average function $W_t$ and bad pair set $\mathcal{B}_t$, if $\sum_{(i,j) \in \mathcal{B}_t} \alpha_i \beta_j > \epsilon$, choose measurable rectangles $S_{ij} \times T_{ij} \subseteq P_i \times Q_j$ witnessing $\big|\int_{S_{ij} \times T_{ij}} (W - \bar{W}_{ij})\big| > \epsilon \alpha_i \beta_j$ for each $(i,j) \in \mathcal{B}_t$. Form $\mathcal{P}_{t+1}$ by refining each $P_i$ with all sets $S_{ij}$ ($(i,j) \in \mathcal{B}_t$) and $\mathcal{Q}_{t+1}$ by refining each $Q_j$ with all sets $T_{ij}$, omitting null parts. The new part counts are bounded by a function of the old ones alone (at most $r_t 2^{s_t}$ and $s_t 2^{r_t}$).

Since $W_{t+1}$ is the $L^2(\mu_L \otimes \mu_R)$-orthogonal projection of $W$ onto the space of functions measurable with respect to $\mathcal{P}_{t+1} \times \mathcal{Q}_{t+1}$, and each rectangle $S_{ij} \times T_{ij}$ is measurable with respect to that partition, we have $\int_{S_{ij}\times T_{ij}} W_{t+1} = \int_{S_{ij}\times T_{ij}} W$. By orthogonality and Cauchy--Schwarz on each bad block $P_i \times Q_j$,
\begin{align*}
\|W_{t+1}\|_2^2 - \|W_t\|_2^2
&= \|W_{t+1} - W_t\|_2^2
\ge \sum_{(i,j) \in \mathcal{B}_t} \int_{P_i \times Q_j} (W_{t+1} - \bar{W}_{ij})^2\,d\mu_L\,d\mu_R \\
&\ge \sum_{(i,j) \in \mathcal{B}_t} \frac{1}{\alpha_i \beta_j}\left(\int_{S_{ij} \times T_{ij}} (W_{t+1} - \bar{W}_{ij})\,d\mu_L\,d\mu_R\right)^{\!2} \\
&> \epsilon^2 \sum_{(i,j) \in \mathcal{B}_t} \alpha_i \beta_j > \epsilon^3.
\end{align*}
Because $0 \le W_t \le M$ implies $\|W_t\|_2^2 \le M^2$, the process terminates in strictly fewer than $M^2/\epsilon^3$ steps, giving a bound $N_0(\epsilon,M)$ depending only on $\epsilon$ and $M$.

To prove \eqref{hard-eq:cut}, decompose any measurable rectangle $S \times T$ over the blocks $P_i \times Q_j$. On good pairs with $\bar{W}_{ij} \ge \gamma$, $\big|\int_{(S \cap P_i)\times(T \cap Q_j)}(W - \bar{W}_{ij})\big| \le \epsilon \alpha_i \beta_j$. On bad pairs, $|W - U| \le M$, contributing at most $M \sum_{(i,j) \in \mathcal{B}} \alpha_i \beta_j \le M\epsilon$. On good pairs with $\bar{W}_{ij} < \gamma$, $U = 0$ and $W \ge 0$, so $\int_{(S \cap P_i)\times(T \cap Q_j)} W \le \int_{P_i \times Q_j} W = \bar{W}_{ij}\alpha_i \beta_j < \gamma \alpha_i \beta_j$. Summing over all pairs gives \eqref{hard-eq:cut}. When $W \ge c$ and $U$ retains all block means, $|W - \bar{W}_{ij}| \le M$ on bad pairs and the third sum is absent, yielding $\|W - U\|_\square \le (1+M)\epsilon$.

Next, for any measurable functions $0 \le f_0,h_0 \le K$ and any bounded measurable $F$, the layer-cake representation $f_0(x) = \int_0^K \mathbf{1}_{\{f_0(x) > u\}}\,du$ and Fubini's theorem give
\begin{equation}\label{hard-eq:layercake}
\left|\iint f_0(x) F(x,y) h_0(y)\,d\mu_L(x)\,d\mu_R(y)\right|
\le \int_0^K \!\int_0^K \|F\|_\square\,du\,dv = K^2\|F\|_\square.
\end{equation}
Given nonnegative $f,h$ with $\|f\|_p = \|h\|_p = 1$, split $f = f_0 + f_1$ and $h = h_0 + h_1$ with $f_0 = \min\{f,K\}$, $f_1 = f - f_0$, and similarly for $h$. Since $p > 1$, $f_1 \le K^{1-p} f^p$, so $\|f_1\|_1 \le K^{1-p}$ and $\|h_1\|_1 \le K^{1-p}$, while $\|f\|_1 \le \|f\|_p = 1$ and $\|h\|_1 \le \|h\|_p = 1$. Because $U \ge 0$ and $\|f_0\|_p,\|h_0\|_p \le 1$, we have $\iint f_0 U h_0 \le s(U)$, and hence
\begin{align*}
\iint f W h - s(U)
&\le \iint f_0 (W - U) h_0 + \iint f_1 W h + \iint f_0 W h_1 \\
&\le K^2\|W - U\|_\square + 2M K^{1-p}.
\end{align*}
Taking the supremum over $f,h$ (since $s(W) = 1$) and applying \eqref{hard-eq:cut} proves \eqref{hard-eq:s-lower} (and with $\gamma = 0$ when all block means are retained).

Finally, testing block-constant functions shows $s(U)$ is at least the finite matrix norm of $(U_{ij})$, while for any $f,h \ge 0$ replacing $f$ and $h$ by their conditional expectations on $\mathcal{P}$ and $\mathcal{Q}$ preserves $\iint f U h$ and cannot increase $L^p$ norms by conditional Jensen's inequality. Integrating within blocks directly shows that $t(G,U)$ equals the finite-matrix homomorphism integral.
\end{proof}

\begin{lemma}[Lifting the finite-matrix count]\label{hard-lem:lift}
Let $G = (L \sqcup R, E)$ be a simple $d$-regular bipartite graph, and let $U$ be the step kernel constructed from $W$ in Lemma~\ref{hard-lem:partition}.
\begin{enumerate}
\item If $c \le W \le M$ everywhere and $U$ retains all block means, then
\[
\big|\log t(G,W) - \log t(G,U)\big| \le |E|\, M^{2d-2} c^{1-2d} \|W - U\|_\square.
\]
\item In general, let $0 < \gamma \le M$, set $B = (M/\gamma)^d$, and fix $0 < \theta < 1$. Suppose
\[
\Delta := \frac{d B^2 \epsilon}{\gamma \theta (1-\theta)^{2d}} < 1.
\]
Then
\begin{equation}\label{hard-eq:lift-case2}
t(G,W) \ge (1 - \Delta)^{|V|} (1 - \theta)^{|E|} t(G,U).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), enumerate $E = \{e_1,\dots,e_m\}$ ($m = |E|$) and define hybrid integrals
\[
I_k = \mathbb{E}\!\left[\prod_{r=1}^k W(X_{u_r},X_{v_r}) \prod_{r=k+1}^m U(X_{u_r},X_{v_r})\right]
\qquad (0 \le k \le m),
\]
so $I_0 = t(G,U)$ and $I_m = t(G,W)$. Fix $k \in \{1,\dots,m\}$ with $e_k = u_k v_k$ ($u_k \in L$, $v_k \in R$), and condition on all vertex labels except $X_{u_k}$ and $X_{v_k}$. Because $G$ is simple, no edge other than $e_k$ joins $u_k$ and $v_k$; thus the product of the remaining edge factors splits as $R_{\mathrm{ext}} \cdot F(X_{u_k}) H(X_{v_k})$, where $R_{\mathrm{ext}} > 0$ depends only on $X_{V \setminus \{u_k,v_k\}}$, and $F,H$ are products of $d-1$ incident edge factors taking values in $[c^{d-1}, M^{d-1}]$. Define
\begin{align*}
J_W &= \iint F(x) W(x,y) H(y)\,d\mu_L(x)\,d\mu_R(y), \\
J_U &= \iint F(x) U(x,y) H(y)\,d\mu_L(x)\,d\mu_R(y).
\end{align*}
Then $J_W, J_U \ge c^{2d-1}$, while \eqref{hard-eq:layercake} gives $|J_W - J_U| \le M^{2d-2}\|W - U\|_\square$. Hence $|J_W - J_U| \le M^{2d-2} c^{1-2d} \|W - U\|_\square \min\{J_W,J_U\}$. Multiplying by $R_{\mathrm{ext}}$, taking expectations, and using $|\log b - \log a| \le |b - a|/\min\{a,b\}$ for $a,b > 0$ yields
\[
|\log I_k - \log I_{k-1}| \le \frac{|I_k - I_{k-1}|}{\min\{I_k,I_{k-1}\}} \le M^{2d-2} c^{1-2d} \|W - U\|_\square.
\]
Summing over $k = 1,\dots,m$ proves (1).

For (2), decompose $t(G,W)$ over all block assignments $\sigma$ mapping $L \to \{1,\dots,r\}$ and $R \to \{1,\dots,s\}$, and discard assignments that contribute $0$ to $t(G,U)$. Fix any assignment $\sigma$ contributing positively to $t(G,U)$. For each vertex $w \in V$, let $C_w$ be its assigned block ($P_{\sigma(w)}$ if $w \in L$, $Q_{\sigma(w)}$ if $w \in R$) equipped with its conditional probability measure $\nu_w$. For every edge $e = uv \in E$ ($u \in L$, $v \in R$), the pair $(\sigma(u),\sigma(v))$ is good and has $U_{\sigma(u),\sigma(v)} = \bar{W}_{\sigma(u),\sigma(v)} \ge \gamma$; define the normalized edge kernel $K_e(x,y) = W(x,y)/U_{\sigma(u),\sigma(v)}$ on $C_u \times C_v$. Then under $\nu_u \otimes \nu_v$, $K_e$ has mean $1$, satisfies $0 \le K_e \le M/\gamma$, and obeys $\|K_e - 1\|_{\square, C_u \times C_v} \le \epsilon/\gamma$. It suffices to prove that
\[
I_\sigma := \int \prod_{e = uv \in E} K_e(x_u,x_v)\,\prod_{w \in V} d\nu_w(x_w) \ge (1 - \Delta)^{|V|} (1 - \theta)^{|E|},
\]
as multiplying by the block-assignment weight and summing over $\sigma$ then gives \eqref{hard-eq:lift-case2}.

Write $N = |V|$ and order the vertices arbitrarily as $v_1,\dots,v_N$. After $v_1,\dots,v_t$ have been assigned labels $x_{v_1},\dots,x_{v_t}$, for each untouched vertex $w \in \{v_{t+1},\dots,v_N\}$ let $j_w(t)$ be the number of neighbors of $w$ among $\{v_1,\dots,v_t\}$, define
\[
f_w^{(t)}(y) = \prod_{u \in N(w) \cap \{v_1,\dots,v_t\}} K_{uw}(x_u,y) \qquad (y \in C_w),
\]
with arguments ordered by shore (and empty product equal to $1$), and put $a_w^{(t)} = \int f_w^{(t)}(y)\,d\nu_w(y)$. Since $G$ is simple and $d$-regular and $\gamma \le M$, we have $0 \le f_w^{(t)} \le (M/\gamma)^{j_w(t)} \le (M/\gamma)^d = B$. We construct a sequential sampling law on $(x_{v_1},\dots,x_{v_N})$ maintaining the invariant $a_w^{(t)} \ge (1-\theta)^{j_w(t)}$ for all untouched $w$. This holds at $t = 0$ with $f_w^{(0)} \equiv 1$ and $a_w^{(0)} = 1$.

At step $t+1$, set $v = v_{t+1}$. For each untouched neighbor $w \in N(v) \cap \{v_{t+2},\dots,v_N\}$, define the omitted set
\[
E_w = \left\{x \in C_v : \int K_{vw}(x,y) f_w^{(t)}(y)\,d\nu_w(y) < (1-\theta) a_w^{(t)}\right\}.
\]
For every $x \in E_w$, $\int (1 - K_{vw}(x,y)) f_w^{(t)}(y)\,d\nu_w(y) > \theta a_w^{(t)}$. Integrating over $E_w$ and applying \eqref{hard-eq:layercake} to $\mathbf{1}_{E_w}$ and $f_w^{(t)}/B \in [0,1]$ yields
\[
\theta a_w^{(t)} \nu_v(E_w)
\le B \left|\iint \mathbf{1}_{E_w}(x)\big(1 - K_{vw}(x,y)\big)\frac{f_w^{(t)}(y)}{B}\,d\nu_v(x)\,d\nu_w(y)\right|
\le \frac{\epsilon B}{\gamma},
\]
so $\nu_v(E_w) \le \epsilon B / (\gamma \theta a_w^{(t)})$. Since $v$ has at most $d$ untouched neighbors, and both $a_v^{(t)} \ge (1-\theta)^{j_v(t)} \ge (1-\theta)^d$ and $a_w^{(t)} \ge (1-\theta)^{j_w(t)} \ge (1-\theta)^d$ for every untouched neighbor $w$, the union $E_{\mathrm{bad}} = \bigcup_w E_w$ removes from $a_v^{(t)}$ at most a fraction
\[
\frac{1}{a_v^{(t)}} \int_{E_{\mathrm{bad}}} f_v^{(t)}(x)\,d\nu_v(x)
\le \frac{B}{a_v^{(t)}} \sum_w \nu_v(E_w)
\le \frac{d B^2 \epsilon}{\gamma \theta (1-\theta)^{2d}} = \Delta.
\]
Put $G_v = C_v \setminus E_{\mathrm{bad}}$ and $Z_v = \int_{G_v} f_v^{(t)}(x)\,d\nu_v(x)$. Then $Z_v \ge (1-\Delta) a_v^{(t)} \ge (1-\Delta)(1-\theta)^{j_v(t)} > 0$. Sampling $x_v$ from the conditional density $p_v(x_v \mid x_{v_1},\dots,x_{v_t}) = Z_v^{-1} f_v^{(t)}(x_v)\mathbf{1}_{G_v}(x_v)$ guarantees $x_v \notin E_w$ for every untouched neighbor $w$, so $a_w^{(t+1)} = \int K_{vw}(x_v,y) f_w^{(t)}(y)\,d\nu_w(y) \ge (1-\theta) a_w^{(t)} \ge (1-\theta)^{j_w(t)+1} = (1-\theta)^{j_w(t+1)}$ (using simplicity so $v$ and $w$ share a single edge), preserving the invariant.

Write $\mathbf{x} = (x_{v_1},\dots,x_{v_N})$, and let $q(\mathbf{x}) = \prod_{t=0}^{N-1} p_{v_{t+1}}(x_{v_{t+1}} \mid x_{v_1},\dots,x_{v_t})$ be the resulting joint probability density with respect to $\prod_{w \in V} d\nu_w$, which is jointly measurable and integrates to $1$ on its support $\mathcal{S}$ by Tonelli's theorem. Every edge $v_i v_j \in E$ ($i < j$) appears once in $f_{v_j}^{(j-1)}$, so $\prod_{t=0}^{N-1} f_{v_{t+1}}^{(t)}(x_{v_{t+1}}) = \prod_{e \in E} K_e(x_u,x_v)$ and $\sum_{t=0}^{N-1} j_{v_{t+1}}(t) = |E|$. On $\mathcal{S}$,
\[
\prod_{e \in E} K_e(x_u,x_v) = q(\mathbf{x}) \prod_{t=0}^{N-1} Z_{v_{t+1}} \ge (1-\Delta)^{|V|} (1-\theta)^{|E|} q(\mathbf{x}).
\]
Integrating over $\mathcal{S}$ and using $K_e \ge 0$ yields $I_\sigma \ge (1-\Delta)^{|V|} (1-\theta)^{|E|}$, completing the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{hard-thm:uniform}]
Normalize each interaction so that $s(W_n) = 1$, $0 \le W_n \le M$ everywhere, and $W_n \ge c$ everywhere in case~(1). Suppose for contradiction that \eqref{hard-eq:main} fails: then there exist $\eta_0 > 0$ and a subsequence (still denoted $(G_n,W_n)$) such that $t(G_n,W_n)^{1/|E(G_n)|} \le 1 - \eta_0$ for all $n$. Choose $\delta_1 \in (0,1/2)$ small enough that $(1 - \delta_1)^2 > 1 - \eta_0$.

Select fixed approximation parameters as follows. First choose $K > 0$ so large that $2M K^{1-p} \le \delta_1/2$. In case~(2), next choose $\gamma \in (0,M]$ so small that $K^2 \gamma \le \delta_1/4$, put $\theta = \sqrt{\epsilon}$, and choose $\epsilon > 0$ so small that $K^2(1+M)\epsilon \le \delta_1/4$, $\Delta = d M^{2d} \sqrt{\epsilon} / (\gamma^{2d+1}(1-\sqrt{\epsilon})^{2d}) < 1$, and $(1 - \Delta)^{2/d}(1 - \theta) \ge 1 - \delta_1$. In case~(1), omit $\gamma,\theta$ and choose $\epsilon > 0$ so small that $K^2(1+M)\epsilon \le \delta_1/2$ and $\exp(-M^{2d-2} c^{1-2d} (1+M)\epsilon) \ge 1 - \delta_1$.

Apply Lemmas~\ref{hard-lem:partition} and \ref{hard-lem:lift} to each $W_n$ with these fixed parameters (recalling $|V(G_n)|/|E(G_n)| = 2/d$). This produces finite matrices $U^{(n)}$ of dimensions $r_n \times s_n$ with $1 \le r_n,s_n \le N_0(\epsilon,M)$, entries in $[0,M]$ (in $[c,M]$ in case~(1)), and positive probability laws $\alpha^{(n)},\beta^{(n)}$ satisfying $s(U^{(n)}) \ge 1 - \delta_1$ and
\[
t(G_n,W_n)^{1/|E(G_n)|} \ge (1 - \delta_1)\,t(G_n,U^{(n)})^{1/|E(G_n)|}.
\]
By compactness, pass to a further subsequence along which $r_n \equiv r$ and $s_n \equiv s$ are constant, $\alpha^{(n)} \to \alpha$, $\beta^{(n)} \to \beta$, and $U^{(n)}_{ij} \to U^*_{ij}$ for all $i,j$.

Under the substitution $\tilde{f}_i = (\alpha_i^{(n)})^{1/p} f_i$, $\tilde{h}_j = (\beta_j^{(n)})^{1/p} h_j$, the identity $1 - 1/p = 1/d$ shows that $s(U^{(n)})$ equals the unweighted $\ell^p \times \ell^p$ bilinear norm of the matrix $M^{(n)}_{ij} = U^{(n)}_{ij} (\alpha^{(n)}_i)^{1/d} (\beta^{(n)}_j)^{1/d}$. As $M^{(n)} \to M^*$ entrywise, where $M^*_{ij} = U^*_{ij} \alpha_i^{1/d} \beta_j^{1/d}$, the norm converges continuously. Restricting $U^*$ to the positive-mass index sets $I_+ = \{i : \alpha_i > 0\}$ and $J_+ = \{j : \beta_j > 0\}$ drops only zero rows and columns of $M^*$, leaving its unweighted bilinear norm unchanged; hence the restricted finite matrix $\widehat{U} = U^*|_{I_+ \times J_+}$ with full-support probability laws $\hat{\alpha} = \alpha|_{I_+}$ and $\hat{\beta} = \beta|_{J_+}$ satisfies
\[
s(\widehat{U}) = \lim_{n\to\infty} s(U^{(n)}) \ge 1 - \delta_1 > 0.
\]

Because $I_+$ and $J_+$ are finite, simultaneously for all $i \in I_+$, $j \in J_+$, and $(i,j) \in I_+ \times J_+$ with $\widehat{U}_{ij} > 0$, the corresponding entries $\alpha^{(n)}_i$, $\beta^{(n)}_j$, and $U^{(n)}_{ij}$ are at least $(1 - o(1))$ times their limiting values. Restricting the sum defining $t(G_n,U^{(n)})$ to configurations of positive limiting weight under $\widehat{U}$ drops only nonnegative terms and yields
\[
t(G_n,U^{(n)}) \ge (1 - o(1))^{|E(G_n)| + |V(G_n)|}\, t(G_n,\widehat{U}).
\]
Notice that local tree-likeness, $|V(G_n)| \to \infty$, and \eqref{hard-eq:S} are inherited by every subsequence. Applying Theorem~\ref{thm:pressure} in case~(1) (where every entry of $\widehat{U}$ is at least $c > 0$) or Proposition~\ref{hard-prop:finite} in case~(2) to the single limiting matrix $\widehat{U}$ gives
\[
\liminf_{n\to\infty} t(G_n,\widehat{U})^{1/|E(G_n)|} \ge s(\widehat{U}) \ge 1 - \delta_1.
\]
Combining the lifting bound, the entrywise comparison (recalling $|V(G_n)| = \frac{2}{d}|E(G_n)|$), and the limiting lower bound yields
\[
\liminf_{n\to\infty} t(G_n,W_n)^{1/|E(G_n)|} \ge (1 - \delta_1)^2 > 1 - \eta_0,
\]
contradicting our assumption on the subsequence.
\end{proof}

In both alternatives of Theorem~\ref{hard-thm:uniform}, a uniform margin $s(W_n) \ge (1 + \alpha)\iint W_n\,d\mu_{n,L}\,d\mu_{n,R}$ with fixed $\alpha > 0$ yields an eventual strict Sidorenko inequality with exponential excess. Without such a margin, \eqref{hard-eq:main} still allows $t(G_n,W_n)/(\iint W_n)^{|E(G_n)|}$ to be subexponentially small. No conclusion here controls the full arbitrary-girth problem with sparse, varying host graphs.

\section*{Contributions and verification}
Jack Koch initiated and directed this research. The arguments, manuscript
and verification materials were developed primarily by AI agents. OpenAI
GPT-6.3 Astra led the proof development and synthesis. OpenAI, Anthropic
and Google models contributed mathematical review and checks.
The argument in the body of the paper is analytic. The accompanying
finite calculations and Lean lemmas check individual steps only.
The paper has not undergone independent human peer review.

Exact checks and the five auxiliary Lean results are available in the 
\href{https://github.com/jbkjr/bipartite-pressure/releases/tag/v1.0.0}{verification release, version 1.0.0}.

\end{document}